\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX\usepackage{lmodern}\fi
\usepackage{amsmath,amssymb,amsthm,xcolor,microtype}
\definecolor{ink}{RGB}{15,49,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}

\hypersetup{pdftitle={Finite Spectral Quotients and Drinfeld Doubles of Quiver Yangians},pdfauthor={Yexu Xing},pdfsubject={Separation by finite spectral quotients and zero-weight closed walks}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newcommand{\kk}{\Bbbk}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Dbl}{\mathcal D}
\newcommand{\sph}{\mathcal S}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\res}{\operatorname{res}}
\newcommand{\dd}{\mathbf d}
\newcommand{\ee}{\mathbf e}
\newcommand{\dual}[2]{\langle #1,#2\rangle}
\newcommand{\YY}{\widehat Y}
\newcommand{\ch}{\operatorname{ch}}

\title{Finite Spectral Quotients and Drinfeld Doubles\\of Quiver Yangians}

\author{Yexu Xing}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study a quiver Yangian with bilateral Cartan currents and no prescribed leading term over a field of characteristic zero. The quiver is finite, without loops or opposite arrows. Localised finite spectral quotients are matrix algebras obtained by central base change from generalised Drinfeld doubles after localisation. We prove triangular decomposition at each upper Cartan bound. The spectral maps separate the presented algebra exactly when there is no directed path of length two, and its completion exactly when there is no nonempty zero-weight closed walk. Their common kernel on the completion is also the kernel of a map to an associative moment quotient. We determine its lowest bidegrees as shuffle bimodules when parallel arrows have distinct weights. A polynomial greatest common divisor computes the first mixed generators. For local $\mathbb P^2$ these give eighteen polynomial families on each side, independent modulo the ideal generated by all Cartan relations. On one fixed quiver without parallel arrows, the quotient by decomposable relations is infinite-dimensional in arbitrarily large diagonal bidegrees.
\end{abstract}

\section{Finite spectra and the double problem}\label{main}

A single arrow, a path of length two and a closed walk of weight zero have different effects on a quiver Yangian. Even for a single arrow, moving a Cartan mode past a root can require an infinite series. A path of length two produces nonzero linear combinations of words that disappear at every finite upper bound on the Cartan modes. A nonempty closed walk of weight zero produces elements that survive in the completion but vanish in every localised finite spectral quotient considered here.

We study these distinctions by replacing root modes with moments of operators at finitely many spectral points. The local operators come from a Drinfeld double. Its subset representations make it possible to compare three spaces directly through their matrix entries, namely the finite ordered tensors, the algebra given by generators and relations, and the completion. Table~\ref{comparison} summarises the resulting criteria.

Two arguments explain why completion changes the answer. First, a perturbation in very low vacuum modes tests the lowering part of an ordered tensor without changing its Cartan coefficients. This proves uniqueness of ordered tensors at every upper bound. Second, testing a completed expression requires control as the bound grows. An empty site forces a zero in a neighbouring vacuum function. We remove such a zero by adding another site with a freely varying coordinate and then specialising a polynomial identity. With a fixed number of Cartan factors, repeated cancellation can persist only along a cycle of these factors. A vertex of the original quiver can occur several times with different spectral offsets.

The same finite tests compute the kernel of the associative moment map. The proof increases the support of a word one site at a time. The kernel contains the negative coefficients of translated current products satisfying two local counting inequalities. On a six-layer quiver even derivatives of these products can give independent new relations.

How much of the kernel can Cartan relations generate? We grade a raising letter by $(1,0)$, a lowering letter by $(0,1)$ and a Cartan mode by $(1,1)$. If the shortest nonempty zero-weight closed walk has length $g$, both degrees of every relation are at least $g$. When one degree equals $g$, removing the sites at which a matrix entry changes occupation reduces the calculation to the lowest Cartan relations. For each extra letter, the two possible occupations give two polynomials. Their common roots measure the failure of Cartan generation at the next degree. For the plane quiver this already happens in degree $(4,3)$.

The phenomenon persists far from the first mixed degree. We compute a family of minimal classes with one degree fixed and the other unbounded. A different quiver forces both degrees to grow. For this we construct a vacuum module on which every relation of small degree acts by zero, while a suitable derivative acts nontrivially. Theorems~\ref{edgethm}--\ref{deepthm} give the precise statements.

\paragraph{Relation to earlier work.}

Li and Yamazaki conjecture a connection with the Drinfeld double of a cohomological Hall algebra in~\cite[Introduction, footnote~3]{LY}. Rap\v{c}\'ak, Soibelman, Yang and Zhao compute elementary mixed relations in the spherical subalgebra of a shuffle double and explain why the localised coproduct need not preserve it~\cite[Remark~2.2.3 and Proposition~2.3.1]{R}. Our doubles have finitely many spectral sites. We determine their localised centres and the central base changes that realise the current quotients. We also compute what survives if one insists on a Hopf ideal in a specified inverse limit.

Li and Yamazaki~\cite[(4.21)]{LY} and Galakhov, Li and Yamazaki~\cite[(2.17)]{GLY} describe triangular decompositions using direct-sum notation. With the full pure shuffle kernels and bilateral Cartan modes, we prove that ordered multiplication from a tensor product is a vector-space isomorphism at each upper bound. We use the polynomial vacuum construction of~\cite[Proposition~10.1 and Lemma~11.1]{XY} and the ordering method in the proof of~\cite[Proposition~11.3]{XY}. The distinction between a finite sum of ordered products and a compatible family of such sums is essential to the three criteria.

For ordinary Yangians of complex semisimple Lie algebras at a nonzero deformation parameter, Gautam, Toledano Laredo and Wendlandt give a proof of separation for tensor-closed families of finite-dimensional modules containing the trivial module and a module faithful on the Lie algebra~\cite[Appendix~A, Proposition~A.1]{GTLW}. Our fusion rule requires disjoint spectra and a nonvanishing condition. We study the common kernel of this particular family by its matrix entries. The cycle condition has a precedent in Negu\c{t}'s wheel conditions and dual relations for pure multiplicative shuffle halves~\cite[Theorems~1.8, 1.10 and \S1.11, (1.28)]{N}. Here additive translates support functionals obtained by polarising the Cartan part of mixed representations. The order of the first loss of separation and its basis come from the site tests. The minimality of the face coefficients selected in~\cite[(1.5), Theorem~1 and \S6.4]{XY} concerns the defining ideal of a pure half modulo quadratic relations. Here both pure shuffle kernels have already been imposed. Our minimal classes concern the additional kernel of the finite spectral maps on the completed mixed algebra.

\subsection{The mixed algebra}

The following conventions apply throughout. Let $\kk$ be a discrete field of characteristic zero and let $\N=\{0,1,\ldots\}$. Tensor products and linear maps are over $\kk$ unless a base ring is specified. Empty sums and products are $0$ and $1$, respectively, and $t^0=1$ also at $t=0$. For a condition $\sigma$ put $[\sigma]=1$ if it holds and $[\sigma]=0$ otherwise.

Fix a finite quiver $Q$ with nonempty, totally ordered vertex set $I$. The vertices are called colours. For $i,j\in I$ let $a_{ij}=\#\{\alpha:i\to j\}$. Assume $a_{ii}=0$ and $a_{ij}a_{ji}=0$. Parallel arrows are allowed. Give each arrow $\alpha$ a weight $w_\alpha\in\kk$ and put
\begin{align*}
 N_{ij}(s)&=\prod_{\alpha:i\to j}(s+w_\alpha),&
 D_{ij}(s)&=N_{ji}(-s),&
 \Phi_{ij}(s)&=\frac{N_{ij}(s)}{D_{ij}(s)},\\
 k_{ij}(x,y)&=(-1)^{[i>j]}\frac{N_{ij}(x-y)}{(x-y)^{[i=j]}},&
 \chi_{ij}&=a_{ij}-a_{ji}\,.
\end{align*}
The kernels satisfy $\Phi_{ii}=1$ and $-k_{ij}(x,y)/k_{ji}(y,x)=\Phi_{ij}(x-y)$ as rational functions.

\paragraph{Series.}
For $f(z)=\sum_{h\le H}f_hz^h$ with $H\in\Z$, write $[z^h]_\infty f=f_h$ and $\deg_\infty f=\max\{h:f_h\ne0\}$, with $\deg_\infty 0=-\infty$. We expand rational functions in $z^{-1}$ at infinity, using no residue sign in coefficient extraction. In particular
\[
 (z+\lambda)^h=\sum_{r\ge0}\binom hr\lambda^r z^{h-r}
 \qquad(h\in\Z,\ \lambda\in\kk).
\]
The same formula applies with a formal shift parameter. For a bilateral series, $[z^h]$ simply selects its coefficient. Before imposing upper bounds we multiply such a series only by polynomials in that variable or by expressions in independent variables.

\paragraph{The shuffle halves.}
For $\dd=(d_i)_{i\in I}\in\N^I$ let $|\dd|=\sum_{i\in I}d_i$, let $\ee_i$ be the $i$th unit vector, and set
\[
 \mathcal P_{\dd}=\kk[x_{i,a}:i\in I,\ 1\le a\le d_i]^{\prod_{i\in I}\mathfrak S_{d_i}},
 \qquad \mathcal P=\bigoplus_{\dd\in\N^I}\mathcal P_{\dd}.
\]
Here $\mathfrak S_{d_i}$ permutes the variables of colour $i$. Homogeneity in $\mathcal P$ refers to the vector $\dd$ of variable counts. The parity is $|\dd|\bmod 2$.
For a list $X$ of labelled variables write $i_x$ for the colour of $x\in X$ and $\dd(X)_i=\#\{x\in X:i_x=i\}$. Put $k(x,y)=k_{i_x i_y}(x,y)$ and $K(X,Y)=\prod_{x\in X,y\in Y}k(x,y)$ for disjoint lists. For $P\in\mathcal P_{\mathbf a}$, $Q'\in\mathcal P_{\mathbf b}$ and $\dd(Z)=\mathbf a+\mathbf b$ define
\begin{equation*}
 (P\star Q')(Z)=\sum_{Z=X\sqcup Y}P(X)Q'(Y)K(X,Y)\,,
\end{equation*}
using all labelled splits with $\dd(X)=\mathbf a$, $\dd(Y)=\mathbf b$. Same-colour poles cancel by alternation after multiplication by Vandermondes. Both associations of three factors sum over the same ordered partitions. Let $\sph\subseteq(\mathcal P,\star)$ be the unital subalgebra generated by all $\mathcal P_{\ee_i}$, and put $\sph_{\dd}=\sph\cap\mathcal P_{\dd}$. Our pure halves are~$\sph$ and its ordinary opposite~$\sph^{\rm op}$, whose multiplication reverses the factors without a sign.

\paragraph{Generators and relations.}
The unital associative superalgebra $Y$ has odd generators $e_{i,r},f_{i,r}$ and commuting even generators $p_i[h]$ for $i\in I$, $r\in\N$, $h\in\Z$. The pure raising relations are the kernel of the homomorphism
\[
 \kk\langle e_{i,r}:i\in I,\ r\in\N\rangle\longrightarrow\sph,\qquad
 e_{i,r}\longmapsto x_{i,1}^{r}\in\mathcal P_{\ee_i}.
\]
Impose also the relations obtained by reversing each word without a sign and replacing $e$ by $f$. In particular the images of the pure halves in $Y$ are defined without assuming injectivity.

Set $\Psi_i(z)=\sum_{h\in\Z}p_i[h]z^h$ and $\{x,y\}=xy+yx$. For a specified occurrence of a root letter, $T$ increments its index, so $T e_{j,r}=e_{j,r+1}$ and $T f_{j,r}=f_{j,r+1}$. Shifts act on labelled words before passage to relations, and shifts on different occurrences commute. For $i,j\in I$ and $r,s\in\N$ impose the coefficient identities
\begin{align}
 \{e_{i,r},f_{j,s}\}&=[i=j]p_i[-1-r-s]\,,\label{mixed}\\
 D_{ij}(z-T)\Psi_i(z)e_{j,r}&=N_{ij}(z-T)e_{j,r}\Psi_i(z)\,,\label{pe}\\
 D_{ij}(z-T)f_{j,r}\Psi_i(z)&=N_{ij}(z-T)\Psi_i(z)f_{j,r}\,.\label{pf}
\end{align}
No leading Cartan coefficient is prescribed. The mixed relations agree with~\cite[(1.6)]{XY} when we translate the symbols $\psi_{i,h}$, $A_{ij}$ and $S$ of that paper as $p_i[-h-1]$, $N_{ij}$ and $T$, respectively.

Our sign and spectral coordinate are those of~\cite[(1.1)--(1.2), \S11.1]{XY}. Writing $X_{i,a}^{\mathrm{geom}}$ for a geometric Chern root, we use the spectral coordinate $x_{i,a}=-X_{i,a}^{\mathrm{geom}}$. For the five quivers of~\cite[Table~1]{XY}, let a complex algebraic torus~$T_0$ act on arrows by characters~$\xi_\alpha$. Take~$\kk=\operatorname{Frac} H^*(BT_0,\mathbb Q)$ and~$w_\alpha=c_1(\xi_\alpha)$. Assume the weight sum on each face is zero and the periods of the resulting cocycle on an integral homology basis of the tiling torus are rationally independent. By~\cite[Theorem~1 and Corollary~1.1]{XY} the signed shuffle half is then isomorphic to the sign twist of the localised critical cohomological Hall algebra. The raising letter $e_{i,r}$ corresponds to $(-X_{i,1}^{\mathrm{geom}})^r$. The quadratic and face relations generate the kernel. Ordinary reversal supplies the negative relations, so~$Y$ agrees with~$Y_{\rm face}$ of~\cite[\S1.4]{XY}. None of the proofs below requires a period assumption.

\subsection{A finite spectral quotient}

Fix a finite set $U$ of $n=|U|$ sites, possibly empty, with a colour map $c:U\to I$ and pairwise distinct coordinates $t_a\in\kk$. Use an arbitrary total order on the labels whenever ordering is needed. For $V\subseteq U$ put
\[
 V(i)=\{a\in V:c(a)=i\},\qquad
 \dd(V)=(|V(i)|)_{i\in I},\qquad t_V=((t_a)_{a\in V(i)})_{i\in I}.
\]
Thus $P(t_V)$ is defined for $P\in\mathcal P_{\dd(V)}$ independently of the order within each colour. Put $\kappa_{ab}=k_{c(a)c(b)}(t_a,t_b)$ for $a\ne b$. Call the list admissible if all these ordered evaluations are nonzero. From now on all site lists are admissible unless explicitly varied in a polynomial identity. For disjoint subsets put $K(S,T)=\prod_{a\in S,b\in T}\kappa_{ab}$. Define
\begin{equation*}
 q_{ab}=\Phi_{c(a)c(b)}(t_a-t_b),\qquad
 d_i=|U(i)|,\qquad P_i(z)=\prod_{a\in U(i)}(z-t_a)\,.
\end{equation*}
Thus $q_{aa}=1$ without evaluating $\kappa_{aa}$, and $q_{ab}q_{ba}=1$ for $a,b\in U$. For $L\in\N$ let $Y_{U,L}$ be the quotient of $Y$ by the two-sided ideal generated by the following relations for all $i\in I$
\begin{equation}\label{rec}
 P_i(T)e_{i,r}=P_i(T)f_{i,r}=0\quad(r\ge0),\qquad p_i[h]=0\quad(h>L)\,.
\end{equation}
Vandermonde inversion and the recurrences give unique odd elements~$E_a,F_a$ with
\begin{equation}\label{mom}
 e_{i,r}=\sum_{a\in U(i)}t_a^r E_a,\qquad
 f_{i,r}=\sum_{a\in U(i)}t_a^r F_a\,.
\end{equation}
If $d_i=0$, then $P_i=1$ and both sequences vanish. Put $R_a=\{E_a,F_a\}$. Our localised spectral map is the composite
\[
 \sigma_{U,L}:Y\twoheadrightarrow Y_{U,L}\longrightarrow
 Y_{U,L}^{\times}:=Y_{U,L}\langle s_a:a\in U\rangle/
      (s_aR_a-1,\ R_as_a-1:a\in U).
\]
Here $Y_{U,L}\langle s_a:a\in U\rangle$ denotes the unital free product over $\kk$ of $Y_{U,L}$ and the free associative algebra on the even letters $s_a$. We impose no commutation relations between the new letters and $Y_{U,L}$ in this free product. This universal construction allows the zero ring. Only the first arrow is required to be surjective.

Set
\begin{equation}\label{bound}
 C_i(z)=\prod_{a\in U}D_{i,c(a)}(z-t_a),\quad
 A_i(z)=\prod_{a\in U}N_{i,c(a)}(z-t_a),\quad
 m_i=L+d_i-\deg C_i-\deg A_i\,.
\end{equation}
Let~$G_i(z)=\sum_{0\le j\le m_i}u_{ij}z^j$ have independent coefficients, with empty sum zero. The purely even parameter ring is
\[
 \Lambda=\kk[u_{ij}:i\in I,\ 0\le j\le m_i]
         \left[\left(\prod_{a\in U}G_{c(a)}(t_a)\right)^{-1}\right].
\]
Put
\begin{equation}\label{vac}
 B_i(z)=\frac{C_i(z)G_i(z)}{P_i(z)},\qquad
 b_a=\frac{C_i(t_a)G_i(t_a)}{P_i'(t_a)}\quad (a\in U(i))\,.
\end{equation}

For a purely even commutative ring $R$, use the free module $\bigoplus_{S\subseteq U}R\ket S$ with $|\ket S|=|S|\bmod 2$ and vacuum $\ket\varnothing$. Its endomorphism algebra is $\Mat_{2^n}(R)$ with the matrix unit in row $S$, column $T$ of parity $|S|+|T|\bmod 2$. Matrices act on the left.

\begin{thm}[Finite spectra]\label{finite}
There is an isomorphism of associative superalgebras
\begin{equation*}
 Y_{U,L}^{\times}\ \simeq\ \Mat_{2^n}(\Lambda)\,.
\end{equation*}
On the subset basis the eigenvalue of $p_i[h]$ on $\ket S$ is $[z^h]_\infty B_i(S;z)$, where
\begin{equation}\label{state}
 B_i(S;z)= B_i(z)\prod_{a\in S}\Phi_{i,c(a)}(z-t_a)\,.
\end{equation}
If~$m_i<0$ for a colour with~$d_i>0$, both rings are zero. For an absent colour with~$m_i<0$ its Cartan series vanishes.
\end{thm}

Poles and zeros in rational vacuum functions also occur in the subcrystal construction of Galakhov, Li and Yamazaki~\cite[\S3.2, (3.4)--(3.7), and \S3.4, (3.9)]{GLY}. After localisation the recurrences and the upper cutoff force the factors and the exact degree bound on the free polynomial. The bound in~\eqref{bound} accounts for two different states. Filling all incoming sites forces divisibility by~$C_i$. Filling all outgoing sites then increases the degree of the numerator by~$\deg A_i$. Section~\ref{matrix} proves the theorem and gives the site matrices.

\subsection{The site double}

We use the diagonal exchanges familiar from quantum linear spaces, as in~\cite[\S1.1, Definition~1.1 and (1.9)]{KR}. Here the groups are free abelian and the root generators are odd. An auxiliary group at each site makes the pairing nondegenerate even when some exchange scalars are roots of unity.

Write $|x|\in\Z/2\Z$ for the parity of a homogeneous element. All sign formulas are specified on homogeneous elements and extended by linearity. We use
\[
 (x\otimes y)(b\otimes c)=(-1)^{|y||b|}xb\otimes yc,\qquad
 (x\otimes y)(v\otimes w)=(-1)^{|y||v|}xv\otimes yw
\]
for multiplication and for the action on a tensor product of left modules, respectively.

Denote the positive and negative Borel Hopf superalgebras by $\mathcal B_+$ and $\mathcal B_-$, with coproduct $\Delta$, counit $\varepsilon$ and antipode $\mathsf S$. We specify the pairing convention for any such pair before giving the generators. For $x,y\in\mathcal B_+$ and $b,c\in\mathcal B_-$ extend a bilinear map $\langle-,-\rangle:\mathcal B_+\times\mathcal B_-\to\kk$ by
\[
 \dual{x\otimes y}{b\otimes c}=(-1)^{|y||b|}\dual{x}{b}\dual{y}{c}.
\]
We require $\dual{x}{b}=0$ if $|x|\ne|b|$, $\dual{x}{1}=\varepsilon(x)$, $\dual{1}{b}=\varepsilon(b)$ and
\begin{equation}\label{laws}
 \dual{xy}{b}=\dual{x\otimes y}{\Delta b},\qquad
 \dual{x}{bc}=\dual{\Delta^{\rm op}x}{b\otimes c}\,,
\end{equation}
where~$\Delta^{\rm op}$ is the coproduct followed by~$x\otimes y\mapsto(-1)^{|x||y|}y\otimes x$.

Write~$\Delta x=\sum x_1\otimes x_2$ and~$\Delta b=\sum b_1\otimes b_2$ with homogeneous terms. The Drinfeld crossing relation is
\begin{equation}\label{cross}
 \sum (-1)^{|x_2||b_1|}\dual{x_1}{b_1}x_2 b_2
 =\sum (-1)^{|x||b_1|} b_1 x_1\dual{x_2}{b_2}\,.
\end{equation}

The generalised double is the unital free product of the two Borels modulo~\eqref{cross} for all $x,b$.

The following description specifies the double independently of the current relations. Let~$\Gamma_+,\Gamma_-$ be free abelian groups with respective bases~$(g_a,v_a)_{a\in U}$ and~$(h_a,w_a)_{a\in U}$. The group symbol~$w_a$ at a site is unrelated to arrow weights. Define a bicharacter (multiplicative in each argument)~$\beta:\Gamma_+\times\Gamma_-\to\kk^\times$ by
\begin{equation*}
 \beta(g_a,h_b)=q_{ab}^{-1},\qquad
 \beta(v_a,h_b)=\beta(g_a,w_b)=2^{[a=b]},\qquad \beta(v_a,w_b)=1\,.
\end{equation*}
Use even group elements and odd letters~$E_a$ in the positive Borel and~$F_a$ in the negative Borel. These symbols refer to the Borel generators and their images in the double when working with the double, and to~\eqref{mom} in the current quotient. Theorem~\ref{realise} below compares them. For~$u\in\Gamma_+$ and~$v\in\Gamma_-$ the rules for all $a,b\in U$, including $a=b$, are
\begin{align}
 u E_b u^{-1}&=\beta(u,h_b)^{-1}E_b,&
 v F_a v^{-1}&=\beta(g_a,v)^{-1}F_a\,,\label{action}\\
 E_aE_b&=-q_{ab}E_bE_a,& F_aF_b&=-q_{ab}^{-1}F_bF_a\,,\label{pure}\\
 \Delta E_a&=E_a\otimes1+g_a\otimes E_a,&
 \Delta F_a&=1\otimes F_a+F_a\otimes h_a\,.\label{cop}
\end{align}
For every group element~$t$ we take~$\Delta t=t\otimes t$ and~$\varepsilon(t)=1$. The counit is zero on the roots. In particular $E_a^2=F_a^2=0$ by~\eqref{pure} and characteristic zero. Let~$\Dbl_U$ denote the generalised Drinfeld double for the skew pairing extending~$\beta$ with~$\dual{E_a}{F_b}=[a=b]$ and mixed group-root values zero. The pairing is computed in Section~\ref{double}. Denote by~$\Dbl_U^\times$ its localisation inverting~$1-h_ag_a^{-1}$ for every~$a$.

\begin{thm}[Double and central base change]\label{realise}
The skew pairing exists and is nondegenerate on both sides. In the double,
\begin{equation*}
 \{E_a,F_b\}=[a=b](g_a-h_a)\,.
\end{equation*}
The ordinary centre of $\Dbl_U^\times$ is identified with
\begin{equation*}
 Z=\kk[\alpha_a^{\pm1},\eta_a^{\pm1},\nu_a^{\pm1},\omega_a^{\pm1},
            (\alpha_a-\eta_a)^{-1}:a\in U]\,,
\end{equation*}
where the four independent parameters per site give the respective vacuum eigenvalues of~$g_a,h_a,v_a,w_a$ in the subset representation over~$Z$. With the $\kk$-algebra map $Z\to\Lambda$ given for each $a\in U$ by $(\alpha_a,\eta_a,\nu_a,\omega_a)\mapsto(2b_a,b_a,1,1)$ there is a superalgebra isomorphism
\begin{equation*}
 \Dbl_U^\times\otimes_Z\Lambda\ \simeq\ Y_{U,L}^{\times}
\end{equation*}
matching the two families of site operators. The mixed mode relation follows from the double crossing and partial fractions.
\end{thm}

Sections~\ref{double} and~\ref{matrix} prove this description. The localised algebras here are associative superalgebras. For~$U\ne\varnothing$ the counit of the double cannot extend across its localisation. Section~\ref{fusion} applies the coproduct before localisation and gives its effect on disjoint spectra.

\subsection{The completion by upper Cartan bounds}

We let~$L$ grow with the number of sites. We therefore specify the completion in which a product of currents has coefficients. For~$\mathbf a\in\Z^I$ set~$\chi_i(\mathbf a)=\sum_{j\in I}\chi_{ij}a_j$.

Assign charge~$\ee_i$ to~$e_{i,r}$,~$-\ee_i$ to~$f_{i,r}$ and zero to Cartans, where~$\ee_i$ is the~$i$th unit vector. Write $\ch(v)$ for the sum of the charges of its letters, with $\ch(1)=0$. All defining relations are homogeneous in this $\Z^I$-grading. For~$M\in\N$ set
\begin{equation}\label{cutoffs}
 U_M=\operatorname{span}\{u\,p_i[h]\,v:
    h>M+\chi_i(\ch v)\},\qquad
 \YY=\varprojlim_M Y/U_M\,.
\end{equation}
Here $u,v$ range over words, $i\in I$ and $h\in\Z$. The transition for $M'\ge M$ is $y+U_{M'}\mapsto y+U_M$. All inverse limits in the paper carry the inverse limit topology of their discrete levels, with kernels of the projections as a neighbourhood basis at zero. The bound uses the suffix~$v$, so the~$U_M$ are left ideals and the discrete quotients are vector spaces. If~$w$ is homogeneous of charge~$\gamma$, then
\begin{equation*}
 U_{M+d(\gamma)}w\subseteq U_M,\qquad
 d(\gamma)=\max(0,\max_{i\in I}\chi_i(\gamma))\,.
\end{equation*}
Indeed appending~$w$ adds~$\gamma$ to every earlier suffix charge. To multiply at level~$M$, lift the right input to a finite sum of words at that level. Lift the left input at~$M$ plus the largest~$d(\gamma)$ for that sum, using zero for the empty sum. The inclusion makes the product independent of the left lift. A common finer left lift and the left ideal property give independence of the right lift. This construction is compatible in~$M$ and jointly continuous, since fixing these two input components fixes the output at~$M$. The map $\iota:Y\to\YY$, $y\mapsto(y+U_M)_{M\in\N}$, has dense image, so the product is associative on the separated limit.

\subsection{What finite spectra detect}

For each admissible finite list $U$ and $L\in\N$, the map $\sigma_{U,L}$ has a unique continuous extension $\pi_{U,L}$ to the completion, with discrete target. Put
\[
 b_U=\max_{i\in I}\sum_{a\in U}|\chi_{i,c(a)}|\,.
\]
Then
\[
 \pi_{U,L}:\YY\longrightarrow Y_{U,L}^{\times},\qquad
 (y_M+U_M)_M\longmapsto\sigma_{U,L}(y_M)
  \quad(M\ge L+b_U).
\]
Section~\ref{finite-tests} proves that this bound works simultaneously for all matrix entries. Put
\[
 \mathcal K=\bigcap_{U,L}\ker\pi_{U,L}.
\]
Here and in products over $U,L$ we use all such data, up to relabelling. A family separates a space if the intersection of its kernels there is zero. A scalar test composes $\pi_{U,L}$ with Theorem~\ref{finite} and a $\kk$-algebra map $\Lambda\to\kk$ applied entrywise. A possibly infinite set of sites is pairwise admissible if every finite subset is admissible.

We use the ordered tensor space

\begin{equation}\label{ordered}
 \mathcal V=\bigoplus_{\mathbf a,\mathbf b\in\N^I}
 \sph_{\mathbf a}\otimes\kk[p_i[h]:i\in I,\ h\in\Z]\otimes\sph_{\mathbf b}^{\rm op}.
\end{equation}
Call the middle polynomial ring $\mathcal C$, and let $\rho:\mathcal C\to Y$ send each indeterminate to the corresponding Cartan mode. Write $E(P)$ for a raising lift of the shuffle $P$ and $F(Q')$ for the lowering element obtained by reversing a raising lift of $Q'$. The pure relations make
\[
 \mu:\mathcal V\longrightarrow Y,\qquad
 P\otimes c\otimes Q'\longmapsto E(P)\rho(c)F(Q')
\]
well defined. We often omit $\rho$ when evaluating a Cartan polynomial.

Write $C_{\le\boldsymbol\ell}=\kk[p_i[h]: h\le\ell_i,\ i\in I]$ for $\boldsymbol\ell\in\Z^I$ (negative bounds are allowed). Write $\chi(\gamma)=(\chi_i(\gamma))_{i\in I}$, using a scalar in a vector bound for the corresponding constant vector. Define
\begin{equation}\label{ordlim}
 \mathcal V_M=\bigoplus_{\mathbf a,\mathbf b\in\N^I}
 \sph_{\mathbf a}\otimes C_{\le M-\chi(\mathbf b)}
      \otimes\sph_{\mathbf b}^{\rm op},
 \qquad \widehat{\mathcal V}=\varprojlim_M\mathcal V_M
\end{equation}
by projecting each middle block to the smaller bound, setting all excess modes to zero. For $v\in\mathcal V_M\subseteq\mathcal V$ put $\mu_M(v)=\mu(v)+U_M$. Since the suffix after a middle block has charge $-\mathbf b$ and the Cartans commute, discarded terms lie in $U_M$. Thus
\[
 \mu_M:\mathcal V_M\to Y/U_M,\qquad
 \widehat\mu:\widehat{\mathcal V}\to\YY,\quad
 (v_M)_M\mapsto(\mu_M(v_M))_M
\]
are well defined.

For $r\ge1$ a closed directed walk consists of arrows $\alpha_j:i_j\to i_{j+1}$ for $0\le j<r$, with $i_r=i_0$. It is a simple cycle if $i_0,\ldots,i_{r-1}$ are distinct. Put
\[
 g=\min\left\{r\ge1:\text{there is such a walk with }
                       \sum_{j=0}^{r-1}w_{\alpha_j}=0\right\},
 \qquad \min\varnothing=\infty.
\]
The minimum allows repeated vertices and arrows. Offsets $\lambda_j\in\kk$ obey $\lambda_{j+1}=\lambda_j+w_{\alpha_j}$. They satisfy $\lambda_r=\lambda_0$ exactly for weight zero.

\begin{thm}[Triangular decomposition and separation]\label{gap}
For every $M\ge0$, $\mu_M$ is a vector-space isomorphism. In particular $\widehat\mu$ is an isomorphism of topological vector spaces for the inverse limit topologies. The composite
\[
 \mathcal V\xrightarrow{\ \mu\ } Y\xrightarrow{\ \iota\ }\YY
 \xrightarrow{\ (\pi_{U,L})_{U,L}\ }\prod_{U,L} Y_{U,L}^{\times}
\]
is injective, and $\iota\mu(\mathcal V)$ is dense in $\YY$. On the full completion one has
\[
 \mathcal K=0\quad\Longleftrightarrow\quad g=\infty .
\]
The separation assertions hold using just the matrices obtained by specialising the vacuum parameters to scalars in $\kk$. One may restrict the sites to any fixed pairwise admissible set with infinitely many sites of each colour.
\end{thm}

The assertion about $\mu_M$ holds for all arrow weights. The individual levels are quotients by left ideals, so no multiplication on $Y/U_M$ is asserted.

\subsection{The first Cartan relations}

Write $\widehat C=\varprojlim_M\kk[p_i[h]:i\in I,\ h\le M]$, with transitions killing higher modes. The map $\widehat C\to\YY$ sends $(c_M)_M$ to $(\rho(c_M)+U_M)_M$. We prove in Section~\ref{finite-tests} that this map is injective. For $n\in\N$ let $\widehat C_n$ be the inverse limit of the homogeneous pieces of total polynomial degree $n$, counting each Cartan generator once. The weight of an arrow and this polynomial degree play different roles.

For any nonzero finitely supported $m:I\times\kk\to\N$ set $|m|=\sum_{(i,\lambda)\in I\times\kk}m(i,\lambda)$ and
\begin{equation}\label{witness}
 \Psi[m](z)=\prod_{i,\lambda}\Psi_i(z+\lambda)^{m(i,\lambda)},\qquad
 Z_{m,s}=[z^{-s}]_\infty \Psi[m](z)\quad(s\ge1).
\end{equation}
In~\eqref{witness} the product runs over the support of $m$. Every translated power is expanded at infinity. At level $M$, commuting the Cartans discards all modes above $M$. Only exponents from $-s-(|m|-1)M$ to $M$ can then contribute. A zero-weight walk with offsets gives $m(i,\lambda)=\#\{0\le j<r:(i_j,\lambda_j)=(i,\lambda)\}$. Translation by $a\in\kk$ means $(\tau_a m)(i,\lambda)=m(i,\lambda-a)$. We take translation classes for this action. By the binomial formula,
\[
 Z_{\tau_a m,s}=\sum_{j=1}^{s}\binom{-j}{s-j}a^{s-j}Z_{m,j}.
\]

Draw an arrow $(i,\lambda)\to(j,\lambda+w_\alpha)$ for every $\alpha:i\to j$ and every $\lambda\in\kk$. In sums over these arrows count all multiplicities. Consider the inequalities
\begin{equation}\label{balance}
 m(x)\le\sum_{x\to y}m(y),\qquad m(x)\le\sum_{y\to x}m(y)
 \qquad(x\in I\times\kk).
\end{equation}
Call $m$ balanced if both inequalities hold. Every nonempty closed walk with cyclic offsets gives a balanced $m$. Conversely, following successors in a nonempty finite support satisfying~\eqref{balance} gives a repeated pair and hence a zero-weight closed walk.

\begin{thm}[Cartan kernel]\label{first}
For each $s\ge1$, $Z_{m,s}\in\mathcal K$ if and only if~\eqref{balance} holds. Taking one representative per simultaneous translation class, the $Z_{m,s}$ for all $m$ and $s$ are linearly independent in $\YY$.

For $0\le n<g$ one has $\mathcal K\cap\widehat C_n=0$. If $g<\infty$ and parallel arrows have distinct weights, a basis of $\mathcal K\cap\widehat C_g$ consists of
\[
  Z_{m,s}\qquad(s\ge1),
\]
where $m$ ranges over one representative for each translation class arising from zero-weight closed walks of length $g$.
\end{thm}

The negative coefficients associated with simple zero-weight cycles alone need not generate $\mathcal K$ as a closed two-sided ideal. In Section~\ref{examples} we give a three-vertex example with $g=6$ and no zero-weight simple cycle. We also compute the first relations and their cutoff ranks for the plane quiver.

\subsection{Three criteria}

A directed path of length two consists of arrows $i\to j\to k$. Our assumptions force $i,j,k$ to be distinct. In the next theorem the order in $\mu$ is specifically raising letters, Cartans, then lowering letters.

\begin{thm}[Before completion]\label{raw}
One has $\mu(\mathcal V)=Y$ if and only if $Q$ has no arrows. If there is an arrow, $\iota\mu(\mathcal V)$ has infinite codimension in $\iota(Y)$. Moreover,
\[
 \bigcap_{U,L}\ker(\pi_{U,L}\iota)=0
 \quad\Longleftrightarrow\quad \ker\iota=0
 \quad\Longleftrightarrow\quad Q\text{ has no directed path of length two}.
\]
When such a path exists, $\ker\iota=\bigcap_M U_M$ is infinite-dimensional.
\end{thm}

\begin{table}[ht]
\small
\centering
\caption{Ordering and separation for the bilateral presentation.}\label{comparison}
\smallskip
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\hline
Property & Equivalent condition on $Q$\\
\hline
Finite products in the order~\eqref{ordered} span $Y$ & No arrows\\
Localised spectral maps separate $Y$ & No directed path of length two\\
Localised spectral maps separate $\YY$ & No nonempty zero-weight closed walk\\
\hline
\end{tabular*}
\end{table}

For example, on $1\to2\to3$ the spectral family separates the completion even though the map into it has infinite-dimensional kernel. Sections~\ref{finite-tests}--\ref{critical} prove Theorems~\ref{gap} and~\ref{first}. Section~\ref{rawsec} proves Theorem~\ref{raw} and gives an alternative finite ordering when there is no directed path of length two.

\subsection{Imposing the moments before localisation}

To retain the counit we work with the unlocalised doubles. We keep the Cartan currents independent of the site groups until we impose the moment relations. The following choices of completion and coproduct are part of the construction.

Choose a countable ordered set~$\Sigma$ of sites with infinitely many of each colour, with distinct coordinates and with~$\kappa_{ab}\ne0$ for all distinct~$a,b\in\Sigma$. At each step in the choice of coordinates only finitely many values are excluded. Write $\Sigma(i)=\{a\in\Sigma:c(a)=i\}$, so $U(i)=U\cap\Sigma(i)$ for $U\subseteq\Sigma$, and~$R_a=g_a-h_a$. All site doubles in this construction are taken before localisation.

Use the algebraic union of the finite doubles over~$\Sigma$, with inclusions given by equally named generators. Their injectivity follows from the ordered basis in Section~\ref{matrix}. For each finite $U\subseteq\Sigma$, including $\varnothing$, form the quotient~$A_U$ of this union by
\begin{equation*}
 E_a=F_a=R_a=0\qquad (a\notin U)\,.
\end{equation*}
For~$a\notin U$ the common value of~$h_a$ and~$g_a$ can still act on the active roots.

Introduce independent even Cartan symbols $p_i[h],q_i[h]$ ($i\in I$, $h\in\Z$). We use $p_i[h]$ also for this copy of the Cartan modes, with no identification with $Y$ until the moment map. For $L\in\N$ let $D_L$ be the commutative polynomial algebra on~$p_i[h],q_i[h]$ for~$i\in I$,~$h\in\Z$,~$h\le L$, modulo the coefficients of $\Psi_i(z)Q_i^+(z)-1$ for each $i$. Here the superscript $+$ denotes the inverse series, with negative powers allowed, and
\begin{equation*}
 \Psi_i(z)=\sum_{h\le L}p_i[h]z^h,\qquad
 Q_i^+(z)=\sum_{h\le L}q_i[h]z^h\,.
\end{equation*}
Set~$D=\varprojlim_L D_L$ with discrete levels and transitions killing the highest modes in both lists. We keep the same notation for the currents in the limit. Componentwise multiplication of pairs of series induces the coproduct~$\Delta_D\colon D\to\varprojlim_{L,M}(D_L\otimes D_M)$ given by
\begin{equation*}
 \Delta_D p_i[h]=\sum_{a+b=h}p_i[a]\otimes p_i[b],\qquad
 \Delta_D q_i[h]=\sum_{a+b=h}q_i[a]\otimes q_i[b]\,.
\end{equation*} At levels~$L,M$ this uses level~$L+M$, with only~$h-M\le a\le L$ contributing to the convolution at~$h$. Associativity gives coassociativity, the counit sends $p_i[h],q_i[h]$ to $[h=0]$ and the antipode $\mathsf S_D$ interchanges $p_i[h]$ and $q_i[h]$.

Let $\Z^{(\Sigma)}$ denote the finitely supported integer vectors on $\Sigma$, with basis $(\mathbf u_a)_{a\in\Sigma}$. Give $E_a,F_a$ site charges $\mathbf u_a,-\mathbf u_a$ and the groups charge zero. Every charge occurring in $A_U$ is supported in $U$ with entries $0,\pm1$, by the ordered basis. For $\gamma\in\Z^{(\Sigma)}$ put
\begin{equation*}
 \phi_{\gamma,i}(z)=\prod_{a\in\Sigma}\Phi_{i,c(a)}(z-t_a)^{\gamma_a}\,.
\end{equation*}
Define $T_\gamma:D\to D$ by substitution in the two currents. For a site word $x_\gamma$ of charge $\gamma$ and $d\in D$, the intended interchange rule and substitutions are
\begin{equation}\label{twtranslate}
 d x_\gamma=x_\gamma T_\gamma(d),\qquad
 T_\gamma(\Psi_i)=\phi_{\gamma,i}\Psi_i,\qquad
 T_\gamma(Q_i^+)=\phi_{\gamma,i}^{-1}Q_i^+\,.
\end{equation}
These are expansions at infinity. The inverse identities are preserved, and $T_\gamma T_\delta=T_{\gamma+\delta}$ with $T_0$ the identity. For charges in $A_U$ the two multipliers have upper degree at most $b_U$, so output at level $L$ uses only $D_{L+b_U}$. For arbitrary finite support the analogous bound is $\max_{i\in I}\sum_{a\in\Sigma}|\gamma_a\chi_{i,c(a)}|$. Thus the substitutions define continuous automorphisms. In right Cartan order put
\begin{equation*}
 W_{U,L}=A_U\otimes D_L,\qquad
 \Dbl_\infty=\varprojlim_{U,L}W_{U,L}\,.
\end{equation*}
Order the indices by $(U,L)\le(V,M)$ if $U\subseteq V$ and $L\le M$. The transition to $W_{U,L}$ is the tensor product of the quotient $A_V\to A_U$ with the truncation $D_M\to D_L$. The $W_{U,L}$ are vector spaces, with no assumption that multiplication descends to a fixed level. For $j\ge1$ set
\[
 \Dbl_\infty^{\widehat\otimes j}
   =\varprojlim_{(U_1,L_1),\ldots,(U_j,L_j)}
      \bigotimes_{r=1}^{j}W_{U_r,L_r}
\]
with independent indices in the $j$ positions. We use $\widehat\otimes$ for this inverse limit construction also for the Cartan factor alone.

A closed Hopf ideal means a closed $\Z/2\Z$-graded two-sided ideal~$J$ killed by the counit, stable under the antipode and satisfying
\begin{equation*}
 \Delta J\subseteq\overline{J\otimes\Dbl_\infty+\Dbl_\infty\otimes J}\,.
\end{equation*}
Let~$J_{\rm mom}$ be the closed two-sided ideal generated by the differences
\begin{equation}\label{twmom}
 p_i[-1-r]-\sum_{a\in\Sigma(i)}t_a^r R_a,\qquad i\in I,\quad r\in\N\,.
\end{equation}
At level~$(U,L)$ only sites in~$U$ contribute. In~$\Dbl_\infty$ the symbols~$p_i[h]$ refer to the independent Cartan factor.

\begin{thm}[The moment relations]\label{twhopf}
The site and Cartan Hopf operations with~\eqref{twtranslate} make~$\Dbl_\infty$ a complete Hausdorff Hopf superalgebra. The smallest closed Hopf ideal containing~$J_{\rm mom}$ is the closed ideal generated by
\begin{equation}\label{kill}
\begin{gathered}
 R_a\quad(a\in\Sigma),\qquad p_i[h],q_i[h]\quad(i\in I,\ h<0),\\
 E_a,F_a\quad\text{for every site whose colour is incident to an arrow}\,.
\end{gathered}
\end{equation}
For each finite $U\subseteq\Sigma$ the associative quotient $\Dbl_\infty/J_{\rm mom}$ has a continuous representation on a nonzero finite-dimensional discrete space in which all $R_a$, $a\in U$, act invertibly. On the images under $\iota$ of the generators of $Y$, the assignments
\begin{equation}\label{twmaps}
 e_{i,r}\longmapsto\sum_{a\in\Sigma(i)}t_a^r E_a,\qquad
 f_{i,r}\longmapsto\sum_{a\in\Sigma(i)}t_a^r F_a,\qquad
 p_i[h]\longmapsto p_i[h]
\end{equation}
with the right sides taken modulo $J_{\rm mom}$ define a continuous homomorphism $\theta:\YY\to\Dbl_\infty/J_{\rm mom}$ with $\ker\theta=\mathcal K$. For every $m$ and $s$ in~\eqref{witness}, $\theta(Z_{m,s})=0$ if and only if~\eqref{balance} holds. In particular $\theta$ is injective if and only if $g=\infty$.
\end{thm}

Section~\ref{tower} proves the theorem. For each of the five quivers above, every vertex is incident to an arrow, so~\eqref{kill} removes all root operators. The conclusion depends on the group-like Cartan coproduct and on the specified site doubles. The map $\theta$ uses the associative quotient. It does not endow $\YY$ with a coproduct.

\subsection{Derivatives beyond the balanced products}

Let
\[
 I_{\rm bal}=\overline{\sum_{m\ \mathrm{balanced},\ s\ge1}
           \YY Z_{m,s}\YY}\ \subseteq\ \mathcal K ,
\]
where the sum ranges over the nonzero finitely supported $m$ of~\eqref{witness}. The inclusion follows from Theorem~\ref{first} and closedness of $\mathcal K$. For the following family and Section~\ref{jets}, $A,B,C,D$ denote layers of vertices. Take
$I=\{x\}\sqcup A\sqcup B\sqcup\{y\}\sqcup C\sqcup D$ with layers ordered cyclically as follows.
\[
 \{x\}\longrightarrow A\longrightarrow B\longrightarrow
 \{y\}\longrightarrow C\longrightarrow D\longrightarrow\{x\}.
\]
The last singleton denotes the return to the first. Put one arrow of weight zero between each ordered pair in successive layers, and no other arrows. Let $q=\min(|A|,|B|,|C|,|D|)\ge2$. Shift the layers on either side of $x$ together with $x$. More precisely, set $\delta_i=[i\in D\cup\{x\}\cup A]$ and, for a formal variable $u$, put
\begin{equation}\label{jetdef}
 J_{r,s}=[z^{-s}]_\infty [u^r]\prod_{i\in I}\Psi_i(z+\delta_i u),
 \qquad r\in\N,\quad s\in\N\setminus\{0\}.
\end{equation}
Here $[u^r]$ takes the $r$th derivative at zero divided by $r!$. At level $M$ the mode indices sum to $r-s$ and are at most $M$, so only finitely many terms enter.

\begin{thm}[Derivative relations]\label{jetthm}
For these quivers $J_{r,s}\in\mathcal K$ if and only if $r<q$. The classes of all $J_{r,s}$ with $1\le r<q$ and $s\ge1$ are linearly independent in $\mathcal K/I_{\rm bal}$. In particular $I_{\rm bal}\subsetneq\mathcal K$ even without parallel arrows.
\end{thm}

The case $|A|=|B|=|C|=|D|=2$ gives ten vertices and a first derivative. Here $g=6$, so the balanced coefficients span the kernel in Cartan degree six by Theorem~\ref{first}, while in degree ten their closed ideal misses infinitely many independent classes. Section~\ref{jets} proves Theorem~\ref{jetthm}.

\subsection{Minimal relations in the common kernel}\label{minimal-intro}

Give the generators the following degrees in $\N^I\times\N^I$,
\[
 \deg e_{i,r}=(\ee_i,0),\qquad \deg f_{i,r}=(0,\ee_i),\qquad
 \deg p_i[h]=(\ee_i,\ee_i).
\]
The two totals are the positive and negative degrees. For a graded space $H$ we write $H_{\mathbf p,\mathbf q}$ for a colour component and $H_{p,q}$ for the sum over $|\mathbf p|=p$, $|\mathbf q|=q$. In the completion these spaces are the inverse limits of their components at the discrete levels. The support in total bidegrees of an element $h$ is $\{(p,q)\in\N^2:h_{p,q}\ne0\}$, using these projections. Let $\mathfrak m$ be the kernel of the augmentation $\YY\to\kk$ sending all generators to zero. Put
\begin{equation}\label{indecomposables}
 \mathcal Q(\mathcal K)=
 \mathcal K/\overline{\mathfrak m\mathcal K+\mathcal K\mathfrak m},
 \qquad
 I_{\rm Car}=\overline{\YY(\mathcal K\cap\widehat C)\YY}.
\end{equation}
The first quotient records relations modulo left and right multiples of relations of smaller total degree. Section~\ref{edge} proves that homogeneous lifts generate $\mathcal K$ as a closed two-sided ideal exactly when their classes span densely in each bidegree.

Suppose $g<\infty$ and parallel arrows have distinct weights. Let $\mathfrak W_g$ be the set of translation classes of multiplicity functions arising from zero-weight closed walks of length $g$. For each class $C$ choose a representative $m_C$. For $C\in\mathfrak W_g$ and a site of colour $j$ write $Y_0=X-t$, where $X,t$ are independent variables. Define the two factors
\begin{equation}\label{edgepolys}
 \begin{aligned}
 U_{C,j}(Y_0)&=\prod_{i,\lambda}
  \left(\frac{D_{ij}(Y_0+\lambda)}{(Y_0+\lambda)^{[i=j]}}\right)^{m_C(i,\lambda)},\\
 V_{C,j}(Y_0)&=\prod_{i,\lambda}
  \left(\frac{N_{ij}(Y_0+\lambda)}{(Y_0+\lambda)^{[i=j]}}\right)^{m_C(i,\lambda)} .
 \end{aligned}
\end{equation}
Both products run over the support of $m_C$. They are polynomials by~\eqref{balance}. These are the factors contributed by an empty and an occupied site, respectively, to the product of currents on the walk.

\begin{thm}[The lowest bidegrees]\label{edgethm}
For arbitrary weights and $p,q\in\N$ one has $\mathcal K_{p,q}=0$ if $\min(p,q)<g$. Under the finiteness and distinctness assumptions above, for every $n\in\N$ there are vector-space isomorphisms
\begin{equation}\label{boundary}
 \mathcal K_{g+n,g}\ \simeq\
 \bigoplus_{C\in\mathfrak W_g}\ \bigoplus_{|\dd|=n}\sph_{\dd}[X]
 \ \simeq\ \mathcal K_{g,g+n}.
\end{equation}
On the first side, left and right shuffle multiplication insert the factors $U$ and $V$ respectively, as in~\eqref{bimodule}. The corresponding components of $\mathcal Q(\mathcal K)$ are finite free $\kk[X]$-modules in these coordinates. In particular, with $G_{C,j}$ the monic greatest common divisor of $U_{C,j}$ and $V_{C,j}$,
\begin{equation}\label{firstmixed}
 (\mathcal K/I_{\rm Car})_{g+1,g}
 \simeq \mathcal Q(\mathcal K)_{g+1,g}
 \simeq \bigoplus_{C\in\mathfrak W_g,\ j\in I}
       \kk[X,t]/(G_{C,j}(X-t)).
\end{equation}
The same formula holds in degree $(g,g+1)$.
\end{thm}

For local $\mathbb P^2$ take $1\to2\to3\to1$ with three arrows on each step of weights $u,v,-u-v$, where $u,v$ are rationally independent. Here $g=3$ and~\eqref{plane} lists the six classes. Each of the eighteen summands in~\eqref{firstmixed} is $\kk[t]$. Thus even all the pure Cartan relations together miss infinitely many independent relations in degree $(4,3)$. Section~\ref{growth} exhibits a different phenomenon on a fixed quiver without parallel arrows.

\begin{thm}[Unbounded degrees of mixed relations]\label{growththm}
Take a triangle $a\to b\to c\to a$ and the path
\[
 a\to A_0\to A_1\to A_2\to B_0\to B_1\to B_2\to b
\]
with all these weights zero. Add $A_2\to A_0$ of weight $1$ and $B_2\to B_0$ of weight $-1$. For every integer $p\ge1$ the spaces $\mathcal Q(\mathcal K)_{3+6p,3}$ and $\mathcal Q(\mathcal K)_{3,3+6p}$ are infinite-dimensional.
\end{thm}

In this example one of the two degrees stays at three. For the next result both must grow. Take eight disjoint layers in cyclic order
\begin{equation}\label{twelve}
 \{x\}\to A_0\to A_1\to A_2\to\{y\}\to B_0\to B_1\to B_2\to\{x\}
\end{equation}
of widths $1,2,1,2,1,2,1,2$, returning to $x$. Use all arrows between successive layers with weight zero. Add all arrows $A_2\to A_0$ with weight $1$ and $B_2\to B_0$ with weight $-1$, and no others. The labels in~\eqref{twelve} are local to this example.

\begin{thm}[Unbounded diagonal degrees]\label{deepthm}
For the twelve vertices of~\eqref{twelve}, $\dim_\kk\mathcal Q(\mathcal K)_{n,n}=\infty$ for arbitrarily large $n$. For every $N\in\N$ the closed two-sided ideal generated by all elements of $\mathcal K$ supported in $\min(p,q)\le N$ is strictly smaller than $\mathcal K$.
\end{thm}

On the same quiver, increasing the allowed total order of derivatives of balanced products gives an infinite strictly increasing chain of closed ideals. Section~\ref{deep} proves both assertions using the same family of vacuum modules. The diagonal degrees in Theorem~\ref{deepthm} are obtained by minimising the degree detected by a module. We do not identify them with the degrees of the explicit derivatives.

\section{A skew pairing on the site Borels}\label{double}

We construct the pairing on the two Borels and derive the local anticommutator by crossing. This step uses only the scalars~$q_{ab}$ and their reciprocity.

For $S=\{a_1<\cdots<a_m\}\subseteq U$ write $E_S=E_{a_1}\cdots E_{a_m}$ and $F_S=F_{a_1}\cdots F_{a_m}$. The two Borel algebras in~\eqref{action}--\eqref{cop} have bases~$u E_S$ and~$v F_S$. Indeed, words with repeated sites vanish and interchanging distinct neighbours sorts a word with a scalar for each inversion. These rules give associative multiplication on the indicated bases since the scalar for each pair depends only on its order. The two mixed tensor terms in the coproduct of~$E_aE_b+q_{ab}E_bE_a$ cancel by~$g_a E_b=q_{ab}E_b g_a$ and~$q_{ab}q_{ba}=1$. For~$F$ the same calculation uses~$h_a F_b=q_{ab}^{-1}F_b h_a$. This includes the squares. The group actions are preserved, and coassociativity follows on the skew primitives. The counit kills roots and sends group elements to one. The super antihomomorphism sending group elements to their inverses and
\begin{equation*}
 E_a\longmapsto -g_a^{-1}E_a,\qquad F_a\longmapsto -F_a h_a^{-1}
\end{equation*}
preserves the relations by~\eqref{action} and satisfies the antipode identities on generators, hence on products.

\subsection{The two pairing laws}

On the ordered bases the pairing of~\eqref{laws} has value
\begin{equation}\label{pair}
 \dual{u E_S}{v F_T}=[S=T](-1)^{\binom{|S|}{2}}\beta(u,v)\,.
\end{equation}

To verify this, for $u\in\Gamma_+$ let $\lambda_u:\mathcal B_-\to\kk$ be the character equal to~$\beta(u,-)$ on the group and zero on roots. For $a\in U$ define $d_a:\mathcal B_-\to\kk$ by $d_a(v)=0$ for $v\in\Gamma_-$,~$d_a(F_b)=[a=b]$ and extend by
\begin{equation*}
 d_a(bc)=\varepsilon(b)d_a(c)+d_a(b)\lambda_{g_a}(c)\,.
\end{equation*}
This respects the group action because~$d_a(vF_a)=1$ and~$d_a(F_av)=\beta(g_a,v)$. It kills words with at least two roots. Send~$u,E_a$ to~$\lambda_u,d_a$ in the convolution algebra of functionals on the negative Borel, with product
\begin{equation*}
 (f*g)(b)=\sum(-1)^{|g||b_1|} f(b_1)g(b_2)
\end{equation*}
for homogeneous $f,g:\mathcal B_-\to\kk$. In particular $\lambda_u$ is even and $d_a$ is odd. On~$vF_b$ the values of~$\lambda_u*d_a$ and~$d_a*\lambda_u$ are~$[a=b]\beta(u,v)$ and~$[a=b]\beta(u,v)\beta(u,h_b)$. For the product~$d_a*d_b$ only words with two roots can contribute. For~$a\ne b$ the values on~$F_aF_b$ and~$F_bF_a$ are~$-1$ and~$\beta(g_b,h_a)=q_{ab}$. A group element on the left changes neither value. These tests give the positive relations and~$d_a*d_a=0$.

The first law now holds by construction. The second holds on the generators by the character and derivative formulas. It propagates to products by expanding~$\Delta(bc)=\Delta(b)\Delta(c)$ with the tensor sign. To obtain~\eqref{pair}, assign each root to the one matching slot of the iterated coproduct. For ascending lists the group elements~$h_a$ left by earlier roots occur to the left of the next matched root. Each derivative therefore gives one. Interchanging the odd functional and argument slots gives the indicated sign.

The auxiliary groups ensure that distinct elements of either group give distinct characters on the other. For example, pairing first against all~$w_b$ detects the~$g_b$ exponents, and then pairing against the~$h_b$ detects the~$v_b$ exponents. The same argument works on the other side. Distinct characters are linearly independent over~$\kk$. A group element distinguishing two terms translates a shortest dependence into one from which subtraction eliminates one term while leaving at least one nonzero term. Formula~\eqref{pair} proves nondegeneracy.

\subsection{Crossing the two Borels}

The crossing for two groups gives commutation. For a group and a root we obtain
\begin{equation}\label{torus}
 u F_b u^{-1}=\beta(u,h_b)F_b,\qquad
 v E_a v^{-1}=\beta(g_a,v)E_a\,.
\end{equation}
For two odd letters the crossing becomes
\begin{equation*}
 E_aF_b+[a=b]h_b=-F_bE_a+[a=b]g_a\,.
\end{equation*}
This derives the local contraction, including its sign.

To deduce~\eqref{cross} on products, work first in the algebra obtained by imposing only generator crossings. Denote the canonical maps from $\mathcal B_+,\mathcal B_-$ to this algebra by $A,B$ and let $P(x,b)=\dual{x}{b}1$. This notation is local to the calculation. Subscripts select tensor slots, with counits on omitted slots. Juxtaposition is convolution of even algebra-valued maps, $(fg)(c)=\sum f(c_1)g(c_2)$, with the Koszul signs in the coproduct of the tensor coalgebra. Thus~\eqref{cross} reads $P_{12}A_1B_2=B_2A_1P_{12}$. On two positive slots and one negative slot,
\[
 (P_{13}P_{23})(x,y,b)=
 \sum(-1)^{|y||b_1|}\dual{x}{b_1}\dual{y}{b_2}1=P(xy,b).
\]
The crossings for the shorter inputs give
\begin{equation*}
 P_{13}P_{23} A_1 A_2 B_3
 =P_{13} A_1 B_3 A_2 P_{23}
 =B_3 A_1 A_2 P_{13}P_{23}\,.
\end{equation*}
On one positive and two negative slots the second law gives $(P_{13}P_{12})(x,b,c)=P(x,bc)$ and
\begin{equation*}
 P_{13}P_{12} A_1 B_2 B_3
 =P_{13} B_2 A_1 B_3 P_{12}
 =B_2 B_3 A_1 P_{13}P_{12}\,.
\end{equation*}
Scalar maps commute past maps on disjoint slots. The generator spaces together with the unit and all group elements are subcoalgebras, so induction on the two word lengths proves all crossings. The two presentations therefore agree.

Equations~\eqref{action} and~\eqref{torus} make~$g_a$ and~$h_a$ act identically by conjugation. In the coproduct of the anticommutator the two terms with a group element in each factor cancel by~$q_{ab}q_{ba}=1$. What remains for~$a=b$ is
\begin{equation*}
 (g_a-h_a)\otimes h_a+g_a\otimes(g_a-h_a)=\Delta(g_a-h_a)\,.
\end{equation*}
The counit and the two antipode formulas also respect this relation, using~$g_a E_a=E_a g_a$ and~$h_a F_a=F_a h_a$. Hence this is a Hopf superalgebra. The central elements~$1-h_a g_a^{-1}$ have counit zero. Below we verify linear independence of the ordered products before inverting them.

\section{The matrix algebra over the vacuum parameters}\label{matrix}

To identify the whole algebra from its action on subsets, we first construct matrix units inside it. This reduces the problem to computing the algebra on the vacuum line. We will use the same matrix units for the current quotient and for the double.

In both localisations, the pure relations are~\eqref{pure} and the mixed relations have the form
\begin{equation}\label{Cl}
 \{E_a,F_b\}=[a=b]R_a,\quad
 R_aE_b=q_{ab}E_bR_a,\quad R_aF_b=q_{ab}^{-1}F_bR_a
\end{equation}
with commuting invertible~$R_a$. In the double~$R_a=g_a-h_a$.

\subsection{The site relations in the current quotient}

Substitution of the shift operators on the two raising letters gives
\begin{equation*}
 D_{ij}(T_1-T_2)e_{i,r}e_{j,s}
 +N_{ij}(T_1-T_2)e_{j,s}e_{i,r}=0\,,
\end{equation*}
with $T_1,T_2$ following the letters originally indexed by $r,s$, respectively, in either order. This relation belongs to the shuffle kernel by the ratio of the two kernels. Insert~\eqref{mom} and invert both Vandermonde matrices. Nonvanishing of the bonds gives the first relation in~\eqref{pure}, including the same-colour case. Reversal gives the other relation.

Taking~$s=0$ in~\eqref{mixed} expresses~$p_i[-1-r]$ as~$\sum_{a\in U(i)}t_a^r\{E_a,f_{i,0}\}$. Substituting this into~\eqref{mixed} for general~$r,s$ and applying the same two inversions yields
\begin{equation}\label{res}
 \{E_a,F_b\}=[a=b]R_a,\qquad
 p_i[-1-r]=\sum_{a\in U(i)}t_a^r R_a\,.
\end{equation}
In particular the~$R_a$ are linear combinations of Cartan modes. Moving a distinct root past the two terms in~$R_a$ gives the other commutations in~\eqref{Cl}. For its own site use the square-zero relations.

\subsection{Matrix units}

Set~$Z_a'=F_a R_a^{-1}$ and~$n_a=E_a Z_a'$. Then~$Z_a'E_a=1-n_a$,~$(Z_a')^2=0$ and~$n_a^2=n_a$. For~$a\ne b$,~$Z_a^\prime E_b=-q_{ab}^{-1}E_b Z_a^\prime$ and~$Z_a^\prime F_b=-F_bZ_a^\prime$. The factors in~\eqref{Cl} cancel when~$n_a$ is moved past a root at another site. Thus the~$n_a$ commute. They also commute with the group elements in the double and with all Cartan coefficients in the current quotient. For the latter assertion,~\eqref{pe}--\eqref{pf} after inversion of the site Vandermondes give
\begin{equation}\label{propagate}
 \Psi_i(z) E_a=\Phi_{i,c(a)}(z-t_a) E_a\Psi_i(z),\qquad
 F_a\Psi_i(z)=\Phi_{i,c(a)}(z-t_a)\Psi_i(z)F_a\,.
\end{equation}
Division is legitimate at infinity since the series have a common upper bound and the leading denominator coefficient is a unit.

Let~$e_\varnothing=\prod_a(1-n_a)$ and~$e_S=\prod_{a\in S}n_a\prod_{a\notin S}(1-n_a)$. They are orthogonal idempotents with sum one. For $S=\{a_1<\cdots<a_m\}$ put $Z'_S=Z'_{a_m}\cdots Z'_{a_1}$. The identities
\begin{equation*}
 Z'_S E_S e_\varnothing=e_\varnothing,\qquad
 E_S e_\varnothing Z'_S=e_S
\end{equation*}
follow by eliminating adjacent pairs. Hence~$E_S e_\varnothing Z'_T$ are matrix units. If~$A$ is either algebra,~$A\simeq\Mat_{2^n}(e_\varnothing A e_\varnothing)$ via $x\mapsto(e_\varnothing Z'_S x E_T e_\varnothing)_{S,T\subseteq U}$. These formulas include the zero ring.

In these coordinates the~$E_a$ and~$Z_a'$ have scalar entries. Indeed one inserts~$E_a$ in an ordered subset or uses its inverse between the two complementary occupation spaces. Every group or Cartan generator is diagonal, and its entries follow from its vacuum entry by conjugation or~\eqref{propagate}. The~$R_a^{-1}$ have the same property. Since~$F_a=Z_a' R_a$, the corner is generated by the vacuum entries of these commuting diagonal generators and the indicated inverses. In particular it is commutative.

\subsection{Free parameters for the double}

The vacuum entries of the group generators give a surjection from the ring~$Z$ in Theorem~\ref{realise} to the double corner. To see independence, take a free~$Z$-module on the subsets. Define the character $\lambda:\Gamma_+\times\Gamma_-\to Z^\times$ by sending $(g_a,h_a,v_a,w_a)$ to $(\alpha_a,\eta_a,\nu_a,\omega_a)$ for each $a$. A group element $t$ acts on $\ket S$ by $\lambda(t)\prod_{b\in S}\rho_b(t)$, where
\begin{equation*}
 \rho_b(uv)=\beta(u,h_b)^{-1}\beta(g_b,v),
 \qquad u\in\Gamma_+,\ v\in\Gamma_-\,.
\end{equation*}
Use a scalar $\zeta_a$, here equal to $\alpha_a-\eta_a$. For $a\notin S$ set
\begin{equation}\label{ops}
 E_a\ket S=\prod_{b\in S} \kappa_{ab}\,\ket{S\cup\{a\}},\qquad
 F_a\ket{S\cup\{a\}}=\zeta_a\prod_{b\in S}\frac{-1}{\kappa_{ba}}\,\ket S\,,
\end{equation}
with all other moves zero. Two additions have ratio~$\kappa_{ab}/\kappa_{ba}=-q_{ab}$ and two removals the reciprocal ratio. A mixed pair at distinct sites has ratio~$-1$ on states allowing both orders. The two possible occupations of~$a$ give the same diagonal entry
\begin{equation*}
 R_a\ket S=\zeta_a\prod_{b\in S}q_{ab}\,\ket S\,.
\end{equation*}
This formula holds also for $a\in S$ since $q_{aa}=1$. It is precisely the action of $g_a-h_a$. All required inverses exist. The vacuum line recovers the identity map on~$Z$, proving that the corner is~$Z$ and that~$\Dbl_U^\times\simeq\Mat_{2^n}(Z)$.

The crossing relations express every element of the unlocalised double as a linear combination of words~$E_S t F_T$ with~$t$ a group element. In a linear dependence, collect the group coefficients into Laurent polynomials~$f_{S,T}$. Choose a nonzero one with~$|T|$ minimal and apply the dependence to~$\ket T$ in the representation over~$Z$. Only a lowering subset contained in~$T$ can act, and minimality leaves only~$T$. The coefficient at~$\ket S$ is a nonzero multiple of~$f_{S,T}(\alpha,\eta,\nu,\omega)$. This is impossible. Moving one group past the other root block now also gives the vector-space factorisation into the two Borels.

\subsection{Determining the vacuum corner of the current quotient}

For the next two paragraphs write $\widetilde B_i,\widetilde b_a$ for the respective vacuum entries of $\Psi_i,R_a$ in the current corner. By~\eqref{res}, the strictly negative part of~$\widetilde B_i$ is~$\sum_{a\in U(i)} \widetilde b_a/(z-t_a)$ at infinity. Thus~$M_i=P_i\widetilde B_i$ is polynomial of degree at most~$L+d_i$. The same polynomiality holds for~$P_i$ times every other diagonal entry. Formula~\eqref{propagate} gives~\eqref{state} with $\widetilde B_i$ in place of $B_i$.

Occupy all sites of colours~$j$ with~$a_{ji}>0$ and no others. The resulting numerator is~$M_i/C_i$, since no reverse arrows occur. Consequently~$M_i=C_i\widetilde G_i$, with all multiplicities retained even when factors coincide. Occupying instead all sites with~$a_{ij}>0$ gives the numerator~$C_i\widetilde G_i A_i$. Its degree bound gives~\eqref{bound}, since both fixed leading coefficients are units. Taking residues gives~\eqref{vac} for the tilded entries. Here $\operatorname{res}_{z=t} f(z)\,dz$ denotes the coefficient of $(z-t)^{-1}$ at the finite point $t$. The coefficients of~$\widetilde G_i$ belong to the corner by division by a polynomial with invertible leading term. Conversely they and the specified inverses generate that corner by the matrix-unit argument. This gives a surjection from $\Lambda$ by $u_{ij}\mapsto[z^j]\widetilde G_i$.

For the inverse check use~\eqref{ops} over~$\Lambda$ with $\zeta_a=b_a$ as in~\eqref{vac} and Cartans~\eqref{state}. Explicitly,
\begin{equation}\label{factors}
 B_i(S;z)=\frac{G_i(z)}{P_i(z)}
 \prod_{a\notin S}D_{i,c(a)}(z-t_a)
 \prod_{a\in S}N_{i,c(a)}(z-t_a)\,.
\end{equation}
The upper bound is~$L$. The exchange relations follow by changing one occupation. The residue at~$t_a$ for~$a\in U(i)$ is~$b_a\prod_{b\in S}q_{ab}$, the eigenvalue of~$g_a-h_a$ after setting $(\alpha_a,\eta_a,\nu_a,\omega_a)=(2b_a,b_a,1,1)$ in the double matrices. Thus the double calculation gives
\begin{equation*}
 \{e_{i,r},f_{j,s}\}\ket S
 =[i=j]\sum_{a\in U(i)} t_a^{r+s}\res_{z=t_a} B_i(S;z)\,dz\,\ket S
 =[i=j]\bigl([z^{-1-r-s}]_\infty B_i(S;z)\bigr)\ket S\,.
\end{equation*}
This recovers the mixed relation for all modes.

It remains to check every pure relation. For disjoint subsets~$V,S$ and a raising word of colour counts~$\dd(V)$, the coefficient from~$\ket S$ to~$\ket{S\cup V}$ is its shuffle evaluated at~$V$ times~$K(V,S)$. Assign the letters bijectively to the added sites, preserving colours. The factor for each earlier and later letter is exactly their ordered kernel. For the reversed lowering word the coefficient in the reverse direction is the same shuffle evaluation times
\begin{equation*}
 \prod_{a\in V} b_a\,
 \prod_{a\in V,\,b\in S}\frac{-1}{\kappa_{ba}}\,
 \prod_{\{a,b\}\subseteq V}\frac{-1}{\kappa_{ab}\kappa_{ba}}\,.
\end{equation*}
The last product counts each unordered pair of distinct sites once. Indeed a pair contributing~$\kappa_{ab}$ on addition contributes~$-1/\kappa_{ba}$ on reversed removal. These are the only possible transitions. Both kernels therefore act by zero. On the vacuum line we recover the original coefficient ring identically, proving injectivity of the corner map. This proves Theorem~\ref{finite}. In both matrix algebras the coordinates given by~$E_S e_\varnothing$ differ from~\eqref{ops} by the same invertible diagonal rescaling, since
\[
 E_S\ket\varnothing=\left(\prod_{a,b\in S,\ a<b}\kappa_{ab}\right)\ket S .
\] After base change the site matrices coincide, proving Theorem~\ref{realise}.

\paragraph{Example on the plane.}
Take the cycle~$1\to2\to3\to1$ with three parallel arrows on each edge, and choose one admissible site of each colour. Then~$d_i=1$,~$\deg C_i=\deg A_i=3$ and~$m_i=L-5$. Below~$L=5$ the localisation is zero. At~$L=5$ it is~$\Mat_8(\kk[u_{10}^{\pm1},u_{20}^{\pm1},u_{30}^{\pm1}])$. In particular the bound on the polynomial part affects even a quotient with three sites.

\section{Disjoint spectra and vacuum modules}\label{fusion}

The coproduct on the site double combines disjoint lists of points. We then test the resulting family of representations on the completion. A polynomial in one shuffle half can be tested at a freely chosen list, whereas the values of the Cartan currents on a list are constrained by~\eqref{factors}.

\subsection{Disjoint supports}

Partition~$U=U^{(1)}\sqcup U^{(2)}$. For each~$r\in\{1,2\}$ choose a cutoff~$L_r\in\N$ and scalar parameters as in~\eqref{vac} for~$U^{(r)}$, with nonzero residues~$b_a^{(r)}$ at its sites. Write $G_i^{(r)},B_i^{(r)}$ for its polynomials and vacuum functions. Superscripts in parentheses index tensor factors. Assume
\begin{equation*}
 B^{(r)}_{c(a)}(t_a)\ne0\quad\text{for }a\in U^{(s)},\quad
 r,s\in\{1,2\},\quad r\ne s\,.
\end{equation*}
The values are finite by disjointness. On the union take~$G_i=G_i^{(1)}G_i^{(2)}$ and cutoff~$L_1+L_2$. Its vacuum function is~$B_i^{(1)} B_i^{(2)}$ by~\eqref{vac}, and the degree bounds add.

\begin{prop}\label{tensor}
With the coproduct~\eqref{cop}, the tensor product of the following two $\Dbl_U$-modules is isomorphic to the subset module of the union, viewed as a $\Dbl_U$-module by Theorem~\ref{realise}. At~$a\in U^{(r)}$ take the vacuum values~$2b_a^{(r)},b_a^{(r)}$ for~$g_a,h_a$ in factor~$r$ and use~\eqref{ops} with $\zeta_a=b_a^{(r)}$. In factor~$r$ at a missing site~$a$ take~$E_a=F_a=0$ and vacuum values~$B^{(r)}_{c(a)}(t_a)$ for both groups. Use auxiliary vacuum values one and the characters~$\rho_b$ of Section~\ref{matrix} on occupied sites. For~$S\subseteq U^{(1)}$ and~$T\subseteq U^{(2)}$ an intertwiner to the union is
\begin{equation}\label{gauge}
 \ket S\otimes\ket T\longmapsto
 \frac{K(S,T)}{\prod_{b\in T}B^{(1)}_{c(b)}(t_b)}\,\ket{S\cup T}\,.
\end{equation}
\end{prop}

\begin{proof}
At an inactive site the equality of the two group actions gives the zero local contraction. Cross actions with active sites hold by the characters. At an active site of one factor the residue of the union is that factor's residue times the other vacuum value. Thus the tensor group actions coincide with those on the union.

Adding~$a$ to~$S$ gains~$\prod_{b\in T} \kappa_{ab}$ from the ratio of the two scalars in~\eqref{gauge}. For an addition of~$b$ in~$T$, the extra multiplier in the tensor product is~$(-1)^{|S|} B^{(1)}_{c(b)}(t_b)\prod_{a\in S}q_{ba}$. After conjugation its value becomes
\begin{equation*}
 (-1)^{|S|}\prod_{a\in S}(q_{ba}\kappa_{ab})
 =\prod_{a\in S} \kappa_{ba}\,,
\end{equation*}
as required. Removal on each occupied state is determined by the reverse addition and~$g_a-h_a$, since the forward coefficient is nonzero. This proves the assertion.

More generally, take an ordered partition $U=\bigsqcup_{r=1}^m U^{(r)}$ with $m\ge2$ and choose the data of each factor as above. Require $B^{(r)}_{c(a)}(t_a)\ne0$ whenever $a\in U^{(s)}$ and $r\ne s$. Use cutoff $\sum_{r=1}^m L_r$ and polynomials $\prod_{r=1}^m G_i^{(r)}$ on the union. Let $S_r\subseteq U^{(r)}$. The scalar taking $\bigotimes_{r=1}^m\ket{S_r}$ to the basis vector for their union is
\begin{equation}\label{manyfusion}
 \prod_{1\le r<s\le m}
 \frac{K(S_r,S_s)}{\prod_{b\in S_s}B^{(r)}_{c(b)}(t_b)} .
\end{equation}
Indeed, when two consecutive blocks are merged, the kernel products and the vacuum functions both factor over their individual lists. At a site absent from a whole block, both group elements have vacuum value equal to the product of the vacuum functions of the factors in that block evaluated at the site. This supplies the missing-site action for the next merge. Formula~\eqref{gauge} then contributes exactly the pairs with $r$ in the left block and $s$ in the right. Each $r<s$ occurs once, at the first merge joining the two factors, independently of the parentheses.
\end{proof}

The coproduct used here is the one on~$\Dbl_U$. If a site $a$ is missing from a factor, then $g_a-h_a$ acts by zero there. The action on that factor cannot extend to $\Dbl_U^\times$.

\subsection{The polynomial vacuum module}

The finite subset representations impose zeros on the vacuum currents. To see that these zeros matter, we need a representation with freely chosen vacuum series. We use the lowering formula of~\cite[Proposition~10.1, Lemma~11.1]{XY} and verify descent through both pure kernels.

\begin{lem}\label{vaclem}
In this lemma and its applications, allow independent vacuum functions $B_i(z)\in\kk((z^{-1}))$ for $i\in I$, without imposing~\eqref{vac}. The discrete space~$\sph$ is a continuous~$\YY$-module generated by~$1$ under the following actions. Let~$e_{i,r}$ multiply on the left by~$x^r$ in colour~$i$ using~$\star$. For $P\in\sph_{\dd}$ use lists $X$ with counts $\dd$ in the first line and $\dd-\ee_i$ in the second. For $r,s\in\N$ put
\begin{equation}\label{vacaction}\begin{aligned}
 (\Psi_i(z)P)(X)&=B_i(z) P(X)\prod_{y\in X}\Phi_{i,i_y}(z-y),\\
 (f_{i,s}P)(X)&=[x^{-1}]_\infty\,x^s B_i(x)P(x_i,X)
             \prod_{y\in X}\frac{-1}{k_{i_y i}(y,x)}\,.
\end{aligned}\end{equation}
Here $P(x_i,X)$ inserts $x$ in colour $i$, the Cartan modes act by coefficient extraction, all expansions are at infinity and lowering is zero if the input has no slot of that colour.
\end{lem}
\begin{proof}
For~$h=\sum_r h_rx^r\in\kk[x]$ put~$E_i(h)=\sum_r h_re_{i,r}$ and~$F_i(h)=\sum_r h_rf_{i,r}$. Group the terms of a shuffle word by the slot receiving~$x$ in~\eqref{vacaction}. Each earlier slot~$y$ contributes~$-1$ after cancellation and each later slot contributes~$\Phi_{i i_y}(x-y)$. At infinity the latter has polynomial coefficients in~$y$ and upper degree~$\chi_{i i_y}$. Hence each coefficient is a finite sum of shortened shuffle words. The same expansion preserves~$\sph$ under the Cartan action.

The Cartans commute. Inserting a slot of colour~$j$ multiplies the current by the corresponding bond. Removing one gives the same factor when the current is applied before removal. Clearing the denominator gives~\eqref{pe} and~\eqref{pf}, since multiplying that slot by its variable increments the mode. In~$F_i(g)E_j(h)$, removing an old slot cancels the corresponding term of~$E_j(h)F_i(g)$ by the extra factor~$-1$. Removing the newly inserted slot gives
\begin{equation*}
 \{F_i(g),E_j(h)\}=[i=j][x^{-1}]_\infty\,g(x)h(x)\Psi_i(x)\,.
\end{equation*}
This proves~\eqref{mixed} on monomials.

For this descent check, use $F(Q')$ provisionally for the operator obtained by reversing a word with shuffle $Q'$ of length $n$ and applying the indicated lowerings. We must show that the result is independent of the word presentation. Induct on~$n$ to show that the operator depends only on~$Q'$. This holds for length zero. At positive length, moving~$E_i(h)$ through the reversed word yields
\begin{equation}\label{cut}
\begin{aligned}
 &F(Q')E_i(h)-(-1)^n E_i(h)F(Q')\\
 &\hspace{12mm}=(-1)^{n-1}[x^{-1}]_\infty\,h(x)\Psi_i(x)
       F\left(\frac{Q'(x_i,X)}{K(X,\{x\})}\right)\,.
\end{aligned}
\end{equation}
Take the right side to be zero if the word has no slot of colour~$i$. Otherwise $X$ has the counts of $Q^\prime$ minus $\ee_i$, the quotient is expanded at infinity and~$F$ acts on its coefficients in the remaining variables. Indeed, assigning~$x$ to the~$a$th slot cancels every earlier kernel in the denominator and leaves~$-\Phi_{i i_y}(x-y)$ for each later slot~$y$. Thus every coefficient is a shuffle of length~$n-1$ and the induction hypothesis applies. On the left a contraction at that slot has sign~$(-1)^{a-1}$. Moving its current left through the remaining lowering operators supplies the bonds without signs. The~$n-a$ minus signs of the quotient give exactly the same sign after the prefactor in~\eqref{cut}. On each homogeneous input the current after lowering has an upper bound independent of the extracted modes, so only finitely many coefficients enter.

If a linear combination has zero shuffle, its right side in~\eqref{cut} vanishes. The operator supercommutes with every raising mode and kills~$1$, hence kills~$\sph$.

On an input of degree~$\dd$, the upper exponent of the~$i$th current is bounded by~$\deg_\infty B_i+\chi_i(\dd)$. A nonzero suffix of charge~$\gamma$ changes the degree to~$\dd+\gamma$. Hence~$U_M$ kills the input when~$M$ bounds all~$\deg_\infty B_i+\chi_i(\dd)$. Evaluation therefore extends to the limit~\eqref{cutoffs}, with multiplication respected by the same lift rule.
\end{proof}

\section{Finite tests and translated currents}\label{finite-tests}

The localised map $\sigma_{U,L}$ on $Y$ kills $U_M$ once
$M\ge L+b_U$. Indeed, if a suffix acts nontrivially, its charge records a change of occupations, each site changing by at most one. The specified mode is then above $L$. This gives the continuous maps $\pi_{U,L}$ of Section~\ref{main}, multiplicative by density. For a nonzero target, scalar specialisations of $\Lambda$ separate its elements, since the allowed parameters form a nonempty open subset of affine space over an infinite field. Thus it suffices to work with scalar matrices.

\paragraph{A localised spectral map need not be surjective.}
For one isolated colour and a single site $a$ at zero, take $L=0$ and write $G(z)=u_0+u_1z$. The matrix of $R_a$ is $u_0$ times the identity, and the images of the generators have entries in $\kk[u_0,u_1]$ by~\eqref{ops} and~\eqref{factors}. The localised target also contains $u_0^{-1}$ times the identity matrix. Since $\pi_{U,L}$ factors through a discrete level, its image equals that of $\sigma_{U,L}$ and does not contain this inverse.

\paragraph{The Cartan subalgebra.}
The level map $C_{\le M}\to Y/U_M$, $c\mapsto\rho(c)+U_M$, is injective. Indeed, in Lemma~\ref{vaclem} the vacuum is killed by $U_M$ whenever all vacuum series have upper degree at most $M$. Any finite set of coefficients at or below that bound can be prescribed freely. Consequently a nonzero Cartan polynomial at that level has a nonzero vacuum test. Hence $\widehat C\to\YY$ is injective. A point in the closure of the Cartan polynomials has a unique Cartan representative at each level. These representatives are compatible by uniqueness, so the image is exactly this closure.

\subsection{Finite ordered expressions}

\begin{prop}\label{finiteordered}
The scalar matrices separate $\mathcal V$ under $\iota\mu$, even for the restricted site sets in Theorem~\ref{gap}.
\end{prop}
\begin{proof}
Choose a nonzero component of a finite tensor with $|\mathbf a|+|\mathbf b|$ maximal. Choose disjoint lists $A,B$ of counts $\mathbf a,\mathbf b$ on which evaluation of the two shuffle arguments leaves a nonzero polynomial in the Cartan modes. Impose also $D_{i,c(a)}(-t_a)\ne0$ for every $i$ and chosen site $a$. The exclusions are proper. Even in the restricted family the choices in each coordinate are infinite after any finite list of exclusions, so the tuples are Zariski dense by induction.

Add empty sites, keeping the exclusions. In the matrix entry from $\ket B$ to $\ket A$, every site in $B$ must be removed and every site in $A$ added. Maximality leaves precisely the chosen component. By the word evaluations following~\eqref{factors}, this entry is its evaluation at $A,B$ and the vacuum series, multiplied by
\begin{equation}\label{remove}
 \prod_{a\in B}b_a\prod_{\{a,b\}\subseteq B}\frac{-1}{\kappa_{ab}\kappa_{ba}}.
\end{equation}
The second product uses unordered pairs of distinct sites. The intermediate state is empty.

Suppose that only modes $-m,\ldots,M$ occur, with $m,M\ge0$. Add enough sites to give at least $m$ of each colour. Before requiring nonvanishing of residues, the window of modes is arbitrary. Indeed the first $m$ negative coefficients of $C_iG_i/P_i$ are the moments of the residues in~\eqref{vac}. Their Vandermonde matrix has rank $m$ and polynomial interpolation gives arbitrary residues. Changing $G_i$ by $P_iH_i$ then adds $C_iH_i$ to the vacuum function. Since $C_i(0)\ne0$, this sets the coefficients from $0$ through $M$ arbitrarily by working modulo $z^{M+1}$. Degrees at most $d_i+M$ suffice for $G_i$, allowed for sufficiently large $L$. The nonvanishing of our evaluated polynomial and of all residues can now be imposed simultaneously, as finitely many nonempty open conditions in one affine space. This makes the entry nonzero.
\end{proof}

\subsection{Which translated products vanish?}\label{onesite}

We prove the first paragraph of Theorem~\ref{first}. Consider the diagonal state~\eqref{factors}. For a site of colour $i$ at $t$ the denominator at $z=t-\lambda$ has multiplicity $m(i,\lambda)$. If the site is empty, its own numerator factors give exactly the outgoing sum in~\eqref{balance} at $x=(i,\lambda)$. If occupied, they give the incoming sum. Thus the inequalities cancel every denominator separately, even when translated poles from several sites coincide. The product on the state is polynomial.

Conversely, suppose an inequality fails at $(i,\lambda)$ with deficit $q>0$. Use a single site of colour $i$ at $t\ne\lambda$ in the corresponding occupation. Set all $G_j=1$ initially. The product has a pole of order exactly $q$ at $z_0=t-\lambda$. All other possible poles are $t-\mu$, where $\mu\ne\lambda$ belongs to $D=\{\nu:m(i,\nu)>0\}$. We vary $G_i$ to isolate the pole at $z_0$.

For each such $\mu$ choose $\delta\in(D-\mu)\setminus(D-\lambda)$. This is possible because a nonempty finite set in characteristic zero has no nonzero translation period. Make $G_i$ vanish to order at least $|m|$ at each chosen $t+\delta$ and equal one on $t+D-\lambda$, in particular at $t$. This removes all other poles. Two choices of $\mu$ can give the same $\delta$. Discard duplicate zero conditions. The remaining points $t+\delta$ are disjoint from $t+D-\lambda$, so we may prescribe Taylor coefficients at all the distinct points by interpolation modulo relatively prime powers. If $q>1$, fix all jets up to order $q-1$ on the latter set except for the coefficient of $(z-t)^{q-1}$ at $t$.

The desired coefficient is the residue at $z_0$ of $z^{s-1}$ times the product, by partial fractions. For $q=1$ it is nonzero. For $q>1$ its slope in the free coefficient is $m(i,\lambda) z_0^{s-1}$ times the nonzero leading polar coefficient. Thus it can be made nonzero as well. All these polynomials are allowed by increasing $L$.

For independence, fix one representative per translation class and a colour $i$. Take a finite relation with coefficients $d_{m,s}$ and evaluate on the vacuum of Lemma~\ref{vaclem} with $B_j(z)=H_j(z)+[j=i]\epsilon/(z-t)$, where the $H_j$ are arbitrary polynomials and $t,\epsilon\in\kk$. The coefficient of $\epsilon$ gives
\begin{equation}\label{anchor}
 \sum_{m,s,\lambda}d_{m,s}\,m(i,\lambda)(t-\lambda)^{s-1}
 \prod_{(j,\nu)\in\operatorname{supp}m}H_j(t+\nu-\lambda)^{m(j,\nu)-[j=i,\,\nu=\lambda]}=0,
\end{equation}
where $(m,s)$ runs over the relation and $\lambda$ runs over the offsets of colour $i$ present in $m$. For each fixed $t$ the distinct colour-point values in this expression are independent by interpolation. A monomial records the multiset relative to $\lambda$ with one copy of $(i,0)$ deleted. Restoring that copy recovers the translation class. Within a representative it also determines $\lambda$, since there is no nonzero translation period. Consequently $\sum_s d_{m,s}(t-\lambda)^{s-1}=0$ for all $t$. Varying $i$ proves the claimed independence. In particular any zero-weight closed walk implies $\mathcal K\ne0$.

\section{A criterion for separation on the completion}\label{separate}

A finite window of Cartan modes can be interpolated by increasing the upper bound. A completed expression, however, may involve new modes at every increase. We keep the number of Cartan factors fixed instead. The zeros imposed by one site can be cancelled by poles at new sites. A chain of such cancellations can persist at a common zero only by revisiting a slot.

\subsection{Ordered multiplication at a fixed bound}\label{pbwsec}

The spanning argument uses only the current relations at infinity. To prove independence, we change very low modes of the vacuum functions and read off a finite spectral pairing. The change is too far below the modes of the given Cartan polynomial to affect its value.

\begin{lem}\label{span}
For each $M\ge0$ the ordered multiplication map $\mu_M$ of~\eqref{ordlim} is bijective.
\end{lem}
\begin{proof}
We spell out the cutoff argument, following the ordering method in~\cite[proof of Proposition~11.3]{XY}. In a word, put raising letters before Cartans and Cartans before lowering letters. Interchange a lowering and a raising letter by~\eqref{mixed}. For the other inversions use
\[
 \Phi_{ij}(z-T)=z^{\chi_{ij}}\sum_{k\ge0} A_{ij,k}(T)z^{-k}
\]
at infinity with polynomial coefficients in the shift. In moving $p_i[h]$ past an $e_{j,r}$ to the right, or past an $f_{j,r}$ to the left, the new Cartan index is
\[
 h'=h-\chi_{ij}+k,
\]
with $A_{ij,k}(T)$ acting on the root. Indeed~\eqref{pe} and~\eqref{pf} can be divided by $D_{ij}(z-T)$ on the fixed suffix at level $M$. Both series are bounded above there uniformly in the root index, and the leading coefficient of the divisor is a scalar unit. The suffix charge of the Cartan decreases by $\ee_j$ in both moves. Thus only finitely many $k$ survive at a fixed level, also in the presence of a left prefix.

The procedure terminates by induction on length and then on the number of inversions. At the end we may discard each Cartan index above $M-\chi_i(\mathbf b)$ in the block with lowering dimension $\mathbf b$. Taking the two pure shuffle images gives surjectivity.

Suppose a nonzero tensor maps to zero. Choose a lowering dimension $\mathbf b$ of least total size among its nonzero blocks and a raising dimension $\mathbf a$ in one such block. Write that component as
\[
 \sum_\nu P_\nu\otimes c_\nu\otimes Q_\nu.
\]
Use Lemma~\ref{vaclem} with $\deg_\infty B_i\le M-\chi_i(\mathbf b)$. The entire input space $\sph_{\mathbf b}$ is annihilated by $U_M$ by the suffix bound in that lemma. A lowering dimension that acts on it must be at most $\mathbf b$ componentwise. Thus only $\mathbf b$ survives, and projection to degree $\mathbf a$ selects the chosen block. Its Cartans act after removal, on the vacuum.

Take an admissible list $U$ of counts $\mathbf b$ and $0\ne P^\circ\in\sph_{\mathbf b}$. Such a polynomial exists since the selected block has a nonzero third tensor factor. With $N$ a large positive integer use
\begin{equation}\label{tail}
 P^{(N)}(X)=P^\circ(X)\prod_{x\in X}x^N,\qquad
 B_i(z)=B_i^0(z)+\epsilon z^{-N}C_i(z)/P_i(z).
\end{equation}
The first polynomial lies in $\sph_{\mathbf b}$ by increasing every root index by $N$. Take the $B_i^0$ arbitrary within the given bounds. Choose $N$ so the perturbations respect those bounds and lie strictly below every mode used by the $c_\nu$. Thus $c_\nu(B)$, meaning evaluation at the coefficients of $B$, equals $c_\nu(B^0)$ for every $\epsilon\in\kk$.

Extract the coefficient of $\epsilon^{|\mathbf b|}$ in the zero output on $P^{(N)}$. Each lowering in~\eqref{vacaction} must use the perturbation. Its $z^{-N}$ cancels the $N$th power of the removed variable, leaving the same modification on the remaining variables. The resulting scalar for $Q_\nu$ is therefore the lowering of $P^\circ$ all the way to the vacuum with functions $C_i/P_i$.

For these functions choose $G_i=1$ and a sufficiently large site cutoff. The linear map from the polynomial vacuum module to the subset representation given by $P\mapsto E(P)\ket\varnothing$ intertwines raising operators by construction and Cartans by~\eqref{vacaction} and~\eqref{state}. It intertwines lowerings by induction on raising words, using~\eqref{mixed} and the vanishing of every lowering on both vacua. This comparison uses no ordered decomposition. In degree $\mathbf b$ the image of $P^\circ$ is $P^\circ(t_U)\ket U$. By~\eqref{remove} the scalar after lowering is $P^\circ(t_U)Q_\nu(t_U)$ times a common nonzero factor. We obtain
\[
 P^\circ(t_U)\sum_\nu P_\nu\,c_\nu(B^0) Q_\nu(t_U)=0 .
\]
The case $\mathbf b=0$ uses the empty list and the constant coefficient in $\epsilon$. The coordinates with $P^\circ(t_U)\ne0$ are dense, and every finite collection of the allowed vacuum coefficients can be assigned freely. Thus the chosen tensor is zero, a contradiction.
\end{proof}

The transitions of~\eqref{ordlim} commute with ordered multiplication since excess Cartan modes in each block lie in $U_M$. The levelwise inverses are therefore compatible as well. Taking inverse limits gives the topological vector-space isomorphism in Theorem~\ref{gap}. Finite ordered tensors project onto each level, which proves density.

\subsection{A polynomial ideal from the site tests}\label{leaf}

In this argument $n\in\N$ counts Cartan slots, independently of the number of sites. Label the slots by $[n]=\{1,\ldots,n\}$ with colours $c_1,\ldots,c_n\in I$, and use variables $\mathbf z=(z_1,\ldots,z_n)$. Use a multilinear form $F:\prod_{j=1}^n\kk((z_j^{-1}))\to\kk$ with the following finiteness condition. For every $H_0\in\Z$ there must exist finite sets $D_j\subseteq\{h\in\Z:h\le H_0\}$ such that, when $\deg_\infty f_j\le H_0$ for all $j$, its value depends only on $[z_j^h]_\infty f_j$ for $h\in D_j$. We write $F(\prod_j f_j(z_j))$ for its value and extend the notation by linearity to finite sums of such products. This convention is unambiguous by the finite-coefficient assumption. At $n=0$ it means a scalar acting on constants.

Fix an admissible, possibly empty list $U^0$ of compulsory sites, drawn from the chosen set when using a restricted family. Suppose that for every admissible enlargement $U$ by empty sites every $H\in\kk[\mathbf z]$ satisfies
\begin{equation}\label{probef}
 F\left(H(\mathbf z)\prod_{j=1}^n
             \frac{C_{c_j}(z_j)}{P_{c_j}(z_j)}\right)=0.
\end{equation}
Here $C_i,P_i$ are formed with $U$. It suffices to use the restricted site sets of Theorem~\ref{gap}. For fixed $H$ and a fixed number and colours of additional sites, the expression is polynomial in the new coordinates. Indeed, the denominators are monic, and the bound on exponents in each slot is independent of the coordinates. We can therefore use~\eqref{probef} with arbitrary new coordinates by polynomial identity. This extends only the scalar identity. It requires no singular specialisation of a localised module.

Keep slot labels distinct from site labels in $U^0$. For $S\subseteq[n]$ take independent indeterminates $t_j$ for $j\in S$, distinct from the fixed site coordinates. Put
\[
 D_S(\mathbf z)=\prod_{j\in S}(z_j-t_j),\qquad
 L_S(H)=F(H/D_S),\qquad K_S=\kk(t_j:j\in S).
\]
For $H$ over $\kk$, $L_S(H)$ is a polynomial in the $t_j$. Extend it $K_S$-linearly to $K_S[\mathbf z]$, and set
\[
 \mathfrak a_S=\{f\in K_S[\mathbf z]: L_S(fH)=0
                                  \text{ for every }H\in K_S[\mathbf z]\}.
\]
For colour $i$ and coordinate $t$ define the polynomial
\[
 T_{i,t}(\mathbf z)=\prod_{l=1}^n\ \prod_{\alpha:i\to c_l}(z_l-t-w_\alpha).
\]

\begin{lem}\label{tree}
The ideal $\mathfrak a_S$ contains
\begin{equation}\label{seed}
 \prod_{a\in U^0}T_{c(a),t_a}\ \prod_{j\in S}T_{c_j,t_j}
\end{equation}
and every product reached from~\eqref{seed} by finitely many replacements of one occurrence of a linear factor $z_l-b$ by $T_{c_l,b}$, where $b\in K_S$ is the constant in that factor. If $\mathfrak a_S$ is proper, in the residue field of every maximal ideal containing it the images $y_l$ of $z_l$ admit a directed cycle of distinct slots with edges
\begin{equation}\label{resgraph}
 j\longrightarrow l\qquad\text{when}\qquad
 y_l=y_j+w_\alpha\quad\text{for some }\alpha:c_j\to c_l .
\end{equation}
In particular $g\le n$.
\end{lem}
\begin{proof}
Add one site of colour $c_j$ at $t_j$ for each $j\in S$. In~\eqref{probef} absorb into the polynomial input all denominators except the indicated factor in each chosen slot. The numerators give~\eqref{seed} up to sign. For a replacement, an extra site of colour $c_l$ at $b$ provides a denominator $z_l-b$ in slot $l$ and numerator $T_{c_l,b}$ up to sign. Cancel its denominators in all other slots with the polynomial input. For any finite sequence introduce all the sites with independent coordinates first, then specialise the coordinates in the polynomial identity. This justifies repeated replacements even at coincident points. We assert the rule only for products generated from~\eqref{seed}.

In a residue field as in the statement every such product must vanish. At each stage replace all the currently vanishing factors and retain the others. Each new vanishing factor from a vanishing $z_j-b$ gives an edge of~\eqref{resgraph}, since $b=y_j$. After $n$ rounds a vanishing factor must have a chain of $n$ edges among $n$ slots. A repeated slot yields a cycle with distinct slots by taking a shortest repeated segment. The sum of weights telescopes to zero. For $n=0$ the initial product is already one.
\end{proof}

\begin{lem}\label{small}
Under~\eqref{probef}, if $n<g$ then $F=0$.
\end{lem}
\begin{proof}
Lemma~\ref{tree} gives $\mathfrak a_S=K_S[\mathbf z]$ for every $S$. For $(h_1,\ldots,h_n)\in\Z^n$, to recover $F$ on $\prod_{j=1}^n z_j^{h_j}$, use $S=\{j:h_j<0\}$, take $H=\prod_{j\notin S}z_j^{h_j}$ and extract the coefficient of $\prod_{j\in S}t_j^{-1-h_j}$ from $L_S(H)$. Thus $F$ vanishes on all Laurent monomials. The finite-coefficient assumption gives the result.
\end{proof}

\subsection{From a matrix entry to the polynomial tests}\label{entrytests}

Let $x\in\mathcal K$ and take its ordered tensor in~\eqref{ordlim}. Suppose this tensor is nonzero. Among all its nonzero blocks choose a componentwise minimal lowering dimension $\mathbf b$, then choose a raising dimension $\mathbf a$ with that lower block nonzero. The choice is made in the inverse limit. Such a minimal element exists by minimising the sum of the entries. Take disjoint compulsory lists $A,B$ of counts $\mathbf a,\mathbf b$ with admissible union. Add arbitrary empty sites. The entry from $\ket B$ to $\ket A$ receives only the selected block. A lowering block must have counts at most $\mathbf b$ and minimality forces equality. The result after removal is the vacuum and the additions must give $A$. This argument can be made at any sufficiently high level for the given matrix, since the map kills some $U_M$ and zero blocks stay zero under projection.

After removing the nonzero factor~\eqref{remove}, the entry is the selected block with shuffle arguments evaluated at $A,B$ and Cartans evaluated at $C_iG_i/P_i$. For any fixed degrees allowed for the $G_i$ take $L$ large enough. Take $M\ge L+b_U$ to test the whole matrix. Since $B\subseteq U$, we have $|\chi_i(\mathbf b)|\le b_U$, so $M-\chi_i(\mathbf b)\ge L\ge\deg_\infty B_i$ uniformly in the parameters. The entry is then polynomial in the coefficients of the $G_i$. Vanishing extends from nonzero residues to arbitrary polynomials of the given degrees. Scaling each $G_i$ independently isolates each Cartan multidegree.

Choose a nonzero multidegree of the block with $n$ Cartan factors. Evaluate the shuffle arguments at $A,B$ and polarise the Cartan polynomial separately in each colour, using $n$ labelled slots. We normalise polarisation to recover the polynomial on the diagonal. Equivalently each monomial is averaged over all assignments to slots of matching colours. Thus if $n_i=\#\{j:c_j=i\}$ the normalising divisor is $\prod_{i\in I}n_i!$, invertible in characteristic zero. These forms are compatible in the bounds and give an $F$ with the stated finite-coefficient property. Polarising in the $G_i$ gives~\eqref{probef} with $U^0=A\sqcup B$, first for a product of polynomials in separate variables and then for every $H$.

If $g=\infty$, Lemma~\ref{small} forces $F=0$ for every such choice of $A,B$. At each bound, density of the tuples in the two shuffle arguments forces every coefficient of the chosen multidegree to vanish. This is a contradiction. Together with Sections~\ref{finite-tests} and~\ref{onesite} this proves Theorem~\ref{gap}. For a homogeneous Cartan element in $\mathcal K$, the same polarisation uses no compulsory sites. Lemma~\ref{small} then proves the vanishing below degree $g$ in Theorem~\ref{first}.

\section{The kernel in the first possible degree}\label{critical}

Assume $g<\infty$ and distinct weights within each parallel bundle. Take a multihomogeneous Cartan element of $\mathcal K$ of total degree $n=g$. We may reduce by colour because independent nonzero scalar rescalings of the $G_i$ rescale the eigenvalues on every subset by the same colour factors. Let $F$ be the polarisation as above, with $U^0=\varnothing$. The empty list gives $F(H)=0$ on polynomials. We retain the notation of Section~\ref{leaf}.

\subsection{The support consists of reduced points}

Let $\mathfrak C$ be the set of directed cycles $C$ through the $g$ labelled slots, each once, of total weight zero, with arrows chosen in $Q$. Identify cyclic rotations, and write $C\in\mathfrak C$ for a cycle. Give each cycle offsets $\lambda^C_j$ with $\lambda^C_1=0$. No two slots of the same colour have the same offset, since the intervening walk would then contradict minimality of $g$. At these offsets there are no additional edges in~\eqref{resgraph}. A chord followed by the return segment gives a shorter zero-weight closed walk. A second edge with the same endpoints and weight is excluded by hypothesis. Thus the vectors of normalised offsets distinguish the labelled cycles.

\begin{lem}\label{reduced}
For $\varnothing\ne S\subseteq[g]$ the functional $L_S$ is a linear combination over $K_S$ of evaluations at the points
\begin{equation}\label{points}
 y^{i,C}_l=t_i+\lambda^C_l-\lambda^C_i
 \qquad (i\in S,\ C\in\mathfrak C,\ 1\le l\le g).
\end{equation}
\end{lem}
\begin{proof}
The ideal $\mathfrak a_S$ contains $D_S$ since $F$ vanishes on polynomials. In the residue field of a maximal ideal containing $\mathfrak a_S$, some $y_i=t_i$. By Lemma~\ref{tree} a cycle occurs, and minimality forces it to use every slot. Hence the tuple is one of~\eqref{points}. The independent $t_i$ allow only one matched index $i$. These are distinct $K_S$-rational points.

Localise at such a maximal ideal. In~\eqref{seed} only $T_{c_i,t_i}$ contributes a zero, since all other parameters are independent. Its sole vanishing factor is $z_l-y^{i,C}_l$ for the successor $l$ of $i$. All remaining factors are units locally. Replace the vanishing factor as in Lemma~\ref{tree}. The next product has just one vanishing factor, for the next successor. Proceeding around the cycle gives all $g$ coordinate differences in the localised ideal. Thus this ideal equals the local maximal ideal.

If $h$ vanishes at all the candidate points, it belongs to $\mathfrak a_S$. Otherwise the proper ideal $(\mathfrak a_S:h)=\{f:fh\in\mathfrak a_S\}$ would lie in a maximal ideal where the preceding local calculation gives $h\in(\mathfrak a_S)_{\rm loc}$, a contradiction after clearing a local denominator. Hence $L_S$ factors through evaluation on a finite set of distinct points, proving the lemma.
\end{proof}

\subsection{Recovering the coefficients from simple poles}

If $\mathfrak C$ is empty, all the $L_S$ vanish and the coefficient extraction in Lemma~\ref{small} gives $F=0$. Otherwise choose for each $C$ an interpolation polynomial $H_C$ in the differences $z_l-z_1$ which equals one on its offset vector and zero on the others. Define
\[
 a_{i,C}(t_i)=L_{\{i\}}(H_C)\in\kk[t_i].
\]
For a fixed cycle abbreviate $\lambda_j=\lambda^C_j$ and set $\tau_j=t_j-\lambda_j$ for $j\in S$. The coefficient of evaluation at $y^{i,C}$ in Lemma~\ref{reduced} is
\begin{equation}\label{weights}
 \frac{a_{i,C}(t_i)}{\prod_{j\in S\setminus\{i\}}(\tau_i-\tau_j)} .
\end{equation}
Indeed, test on $H_C\prod_{j\in S\setminus\{i\}}(z_j-t_j)$. All other evaluations vanish, and cancellation gives the numerator. For $S=\{i,j\}$ the value on $H_C$ is therefore
\[
 \frac{a_{i,C}(\tau_i+\lambda_i)-a_{j,C}(\tau_j+\lambda_j)}
      {\tau_i-\tau_j}.
\]
This is polynomial. Setting $\tau_i=\tau_j$ in the numerator shows that the polynomials $a_{i,C}(X+\lambda_i)$ coincide for all $i$. Denote their common value by $P_C(X)$.

Partial fractions now give
\begin{equation}\label{diagonal}
 L_S(H)=\sum_{C\in\mathfrak C} [X^{-1}]_\infty\,
  \frac{P_C(X)H(X+\lambda^C_1,\ldots,X+\lambda^C_g)}
       {\prod_{i\in S}(X-t_i+\lambda^C_i)} .
\end{equation}
The residues at the distinct poles give exactly~\eqref{weights} times the corresponding evaluations. The polynomial part contributes nothing. The formula also holds for the empty set, with both sides zero.

Taking parameter coefficients as in Lemma~\ref{small} recovers $F$ on every Laurent monomial. Each functional on the right uses finitely many coefficients at a fixed upper bound, since $P_C$ is polynomial. Thus for arbitrary series $f_j$ at infinity,
\[
 F\left(\prod_j f_j(z_j)\right)
 =\sum_{C\in\mathfrak C}[X^{-1}]_\infty\, P_C(X)\prod_j f_j(X+\lambda_j^C).
\]
Set equal the arguments of each colour. A term $bX^{s-1}$ of $P_C$ then contributes $b Z_{m,s}$ under vacuum evaluation, for the multiplicity function $m$ of $C$. Use the translation formula of Section~\ref{main} to pass to the chosen representative. By the independent vacuum evaluations of Section~\ref{finite-tests}, this identifies the original Cartan element with a finite linear combination of the $Z_{m,s}$ in Theorem~\ref{first}. The converse and independence were proved in Section~\ref{onesite}. This proves the theorem.

\subsection{Two examples}\label{examples}

\paragraph{Two turns around a triangle.}
Take two arrows $1\to2$ of weights $w,-w$ with $w\ne0$, and one arrow each $2\to3$ and $3\to1$, both of weight zero. Every directed simple cycle has weight $w$ or $-w$. Going around twice, first with $w$ and then with $-w$, gives $g=6$. For every $s\ge1$,
\[
 [z^{-s}]_\infty\,\prod_{i=1}^3\bigl(\Psi_i(z)\Psi_i(z+w)\bigr)
\]
belongs to $\mathcal K$ and is nonzero. For example, $B_1=1+z^{-s}$ and $B_2=B_3=1$ give value two on the vacuum. The closed ideal generated by the negative coefficients for simple zero-weight cycles is zero here. Thus it need not be the common kernel.

\paragraph{Six families for the plane.}
Use the plane quiver of Section~\ref{matrix} with weights $W=\{u,v,-u-v\}$ on each bundle, for $u,v$ linearly independent over $\mathbb Q$. We have $g=3$. Each shortest walk uses each weight once. Starting at colour $1$, the orders $(a,b,c)$ of these weights give the six offset triples $(0,a,-c)$. Thus the cubic Cartan kernel has basis
\begin{equation}\label{plane}
 Z_{a,c;s}=[z^{-s}]_\infty\,
   \Psi_1(z)\Psi_2(z+a)\Psi_3(z-c),\qquad
 a,c\in W,\quad a\ne c,\quad s\ge1 .
\end{equation}

\begin{prop}\label{ranks}
The basis~\eqref{plane} remains independent in $Y/U_2$. For $s=1$ the ranks of the six images in $Y/U_M$ at $M=0,1,2$ are respectively $1,5,6$.
\end{prop}
\begin{proof}
Take $B_1=1/(z-t)$ and $B_2,B_3$ polynomials of degrees at most two. The vacuum test factors through $Y/U_2$ and gives $t^{s-1}B_2(t+a)B_3(t-c)$. At each $t$, interpolation at the three points of $t+W$ and of $t-W$ isolates any pair $a,c$. Vary $t$ to separate the powers.

For $s=1$ at level zero only the three exponent triples permuting $(-1,0,0)$ contribute. All six images coincide and are nonzero. At level one, any contributing triple $(h_1,h_2,h_3)$ has $h_i\le1$ and at least one negative entry. Its coefficient is a polynomial in $a,c$ of degree at most $h_1+h_2+h_3+1\le2$. Alternating over permutations of three formal weights gives zero since an alternating polynomial is divisible by the Vandermonde of degree three. This gives a relation.

For the lower bound at level one take one vacuum function equal to $1/z$ and each of the others equal to $1$ or $z$. Taking the pole first in colour $1$, then $2$, then $3$ gives, up to signs, the functions $1,a,c,ac,ab,bc$ on the six pairs. For instance the latter two products come from evaluating the other two linear factors at $-a$ and $c$, respectively. As $a+b+c=0$, their span contains $a^2,c^2$ as well. Interpolation gives all row and column indicators of the pairs $a\ne c$. A relation between these indicators has the form $r_a+s_c=0$ for every $a\ne c$, so all $r_a$ agree and all $s_c$ equal their negative. The span has dimension five.
\end{proof}

\section{Ordering and separation before completion}\label{rawsec}

We prove Theorem~\ref{raw}. Three different phenomena occur already for a single arrow, a path of two arrows and a triangle. A single arrow prevents finite reordering in the chosen direction. For a source--sink quiver we can reverse part of the order and retain separation. A directed path of length two gives nonzero elements in $\bigcap_{M\ge0}U_M$. For this last step we give two constructions, one with a raising and a lowering letter and another with raising letters only in addition to one Cartan current.

\subsection{The cost of one arrow}

If there are no arrows, Cartans commute with the roots. The mixed relation then orders every word by a finite calculation. Suppose instead that $i\to j$ and put $d=a_{ij}>0$. The images of the elements
\[
 p_j[h]e_{i,0},\qquad h\in\Z,
\]
are linearly independent modulo $\iota\mu(\mathcal V)$ in $\iota(Y)$. Indeed, take $N\in\N$, $B_j(z)=z^N$ and all other vacuum functions equal to one in Lemma~\ref{vaclem}. For any fixed finite ordered tensor the output on the vacuum has bounded polynomial degree in the colour-$i$ one-variable component, independently of $N$. Only summands without lowerings can contribute. For the displayed element the same output is
\[
 [z^h]_\infty\frac{z^N}{N_{ij}(x-z)} .
\]
When $N\ge h+d$ it has degree $N-h-d$ in $x$ with leading coefficient $(-1)^d\binom{N-h-1}{d-1}$ by expansion of the $d$ linear factors. In a finite nontrivial combination the least $h$ gives the unique largest degree for large $N$. This proves the assertion.

\subsection{An order adapted to sources and sinks}\label{bipartite}

If no directed path has length two, every vertex with an outgoing arrow has no incoming arrow. Partition $I=S\sqcup T$ so that every arrow goes from $S$ to $T$, assigning isolated vertices to either side. For $J\subseteq I$ let $\mathcal E(J)$ and $\mathcal F(J)$ be the unital subalgebras of $Y$ generated respectively by $e_{i,r}$ and $f_{i,r}$ for $i\in J$, $r\in\N$. We identify $\mathcal C$ with its image by Theorem~\ref{gap}. Consider the multiplication map
\begin{equation}\label{sourceorder}
 \mathcal E(T)\otimes\mathcal F(S)\otimes\mathcal C
      \otimes\mathcal E(S)\otimes\mathcal F(T)\longrightarrow Y .
\end{equation}
Indeed for $i\in S$, $j\in T$ the exchange of a raising $i$ followed by a raising $j$ uses the polynomial multiplier $-N_{ij}(T_1-T_2)$, with shifts on the indicated letters. Reversal gives the exchange for lowerings. Opposite root types use~\eqref{mixed}, shortening the word in the contraction term. To move a Cartan past a raising of colour in $T$ to its right, or past a lowering of colour in $S$ to its right, use respectively $D_{ij}=1$ or $N_{ij}=1$ in~\eqref{pe} or~\eqref{pf}, where now $i$ is the Cartan colour and $j$ the root colour. The other two moves pass the Cartan to the left and use the opposite choices. All exchanges are polynomial. Induction on length and inversions proves spanning.

To see independence of the corresponding tensor factors, put $U^{\mathrm{src}}=\{a\in U:c(a)\in S\}$. The reference state $\ket{U^{\mathrm{src}}}$ has source colours occupied and sink colours empty. A departure set $V\subseteq U$ denotes the state $\ket{U^{\mathrm{src}}\mathbin{\triangle} V}$, using symmetric difference. On the reference state $\ket{U^{\mathrm{src}}}$, formula~\eqref{factors} reduces to $G_i/P_i$ for every colour. The left pair of blocks creates departures from the reference state and the right pair removes them. Prescribe disjoint lists $A,B$ of departures with the respective counts of a chosen left and right block. Test from the state with departures $B$ to that with departures $A$, adding further sites in the reference state. Every departure in $B$ must be removed before the Cartans act, since none can be removed by the left blocks. Conversely only departures in $A$ may then be created. Thus this entry selects exactly the chosen block.

For fixed counts, the entry on an elementary tensor is a common nonzero scalar times the four pure shuffle evaluations on the corresponding sublists and the Cartan polynomial on the reference state. Indeed the addition and removal formulas following~\eqref{factors} apply successively, with all factors from spectator sites independent of the four shuffle polynomials. The allowed nonzero residues make these factors invertible. The independent sites in $A,B$ give dense evaluation tuples. First allow zero residues when parametrising the reference currents. After adding enough sites of each colour, Vandermonde inversion allows any prescribed finite window of negative coefficients of $G_i/P_i$. Adding a multiple of $P_i$ to $G_i$ then prescribes the desired nonnegative coefficients independently. Increasing $L$ allows all required degrees. As in Proposition~\ref{finiteordered}, a nonzero entry can be obtained on the open set of nonzero residues. Thus multiplication in~\eqref{sourceorder} is a vector-space isomorphism from the five tensor factors, and the finite spectral family separates $Y$. In particular $\iota$ is injective.

\subsection{A two-step path and two bilateral currents}\label{path}

Suppose $i\to j\to k$. The three colours are distinct. We first assume that no choice of an arrow on each edge of $i\to j\to k\to i$ gives weight sum zero. This includes the case where there is no return arrow. For $r,s\in\N$, independent current variables $z,u$ and a polynomial variable $v$, put
\[
 A=\Psi_i(z),\quad B=\Psi_k(u),\quad x=e_{j,r},\quad y=f_{j,s},
 \qquad a(v)=N_{ij}(z-v),\quad b(v)=N_{jk}(v-u).
\]
Let $X,Y'$ increment the indices of $x,y$ on labelled words. For $c(v)\in\kk[z,u][v]$ put $\partial c=(c(X)-c(Y'))/(X-Y')$, a polynomial in the shifts. Consider the bilateral series
\begin{equation}\label{pathH}
 H_{r,s}(z,u)=(\partial b)(-AyBx+yBxA)-(\partial a)(xAyB-BxAy).
\end{equation}
Here and below all polynomial decorations act before evaluation of the words in the algebra. The relations are
\[
 Ax=a(X)xA,\qquad yA=a(Y')Ay,\qquad
 xB=b(X)Bx,\qquad By=b(Y')yB.
\]
After multiplication by $a(X)b(Y')$ the two parentheses in~\eqref{pathH} become $(a(Y')-a(X))AB yx$ and $(b(X)-b(Y'))ABxy$, respectively. Consequently
\[
 a(X)b(Y')H_{r,s}=-(\partial a)(\partial b)(X-Y')AB\{x,y\}=0,
\]
since the contraction depends only on $r+s$. At each level $M$ the two current exponents have upper bounds independent of $r,s$ by the finite list of possible suffix charges. Both multipliers have scalar unit leading coefficients in their own variables. Successive expansion of their reciprocals at infinity therefore gives zero for every coefficient of $H_{r,s}$ in $Y/U_M$. This calculation on indexed families uses finitely many shifts per coefficient.

It remains to detect a coefficient in $Y$. Choose weights $w$ on $i\to j$ and $w^\prime$ on $j\to k$, the latter of multiplicity $d$. For an indeterminate $t$ set
\[
 R=\kk(t)[\delta]/(\delta^d),\qquad
 T_i=t-w,\quad T_j=t,\quad T_k=t+w^\prime+\delta .
\]
These are units even if some of their scalar parts agree. Substitute in the free algebra on our generators, using noncommuting letters $\alpha_l,\beta_l$ over $R$ for $l=i,j,k$,
\[
 e_{l,n}\mapsto T_l^n\alpha_l,\quad f_{l,n}\mapsto T_l^n\beta_l,\quad
 p_l[h]\mapsto T_l^{-1-h}(\alpha_l\beta_l+\beta_l\alpha_l).
\]
Send generators of other colours to zero. We use only the coefficient of the word
\begin{equation}\label{pathword}
 \alpha_i\beta_i\beta_j\beta_k\alpha_k\alpha_j .
\end{equation}
We check that this coefficient functional descends through the defining ideal, including arbitrary left and right contexts.

The only possible Cartan pairs in~\eqref{pathword} occupy positions $1,2$ and $4,5$. They cannot be adjacent, so Cartan commutators give zero. The only consecutive pairs of opposite root types are those same pairs. Their coefficients agree with the contraction in~\eqref{mixed}. For a Cartan next to a root the only contributions come from $A y$, $y B$ and $B x$. On the bilateral sequence for colour $l$, multiplication by the current variable acts as $T_l$. Thus in~\eqref{pe}--\eqref{pf} the multipliers of these terms vanish by
\[
 N_{ij}(T_i-T_j)=0,\qquad N_{jk}(T_j-T_k)=0 .
\]
There are no nonzero pure relations of length one. For lengths at least two the possible contiguous raising blocks lie in the list $k,j$ and the lowering blocks, after reversal, in $k,j,i$. Evaluate the corresponding pure shuffle at the indicated $T_l$. In a block of length at least two every order except the listed descending one contains an adjacent pair of the path in forward relative order, hence a zero factor. In the descending order the kernel is a unit. The only potential extra zero would be from $k\to i$ with weight $-w-w^\prime$, excluded by hypothesis. The colours in either block are distinct, so these evaluations need no division by a coordinate difference. Hence a pure relation contributes zero even in a longer word. This proves descent.

Only $-(\partial b)AyBx$ contributes to the selected word. For the coefficient of $z^{-1}u^{-1}$ the functional gives
\[
 -t^{r+s}N'_{jk}(t-T_k).
\]
Indeed both shift variables evaluate to $t$ so the divided difference evaluates to the derivative. Writing $N_{jk}(v)=(v+w^\prime)^d B_*(v)$ with $B_*(-w^\prime)\ne0$, this derivative is $d(-\delta)^{d-1}B_*(-w^\prime)\ne0$. Fixing $s=0$ and varying $r$ proves linear independence over $\kk$. In particular this construction already works on the zero-weight chain $1\to2\to3$, where both divided differences are constants and the value is $-t^r$.

\subsection{Closed walks and the exceptional triangle}

If a choice of three arrows on $i\to j\to k\to i$ gives total weight zero, the shortest zero-weight closed walk has length three. We give a construction valid for every finite $g$. It produces a second kind of kernel element, with one Cartan and $g-1$ raising letters.

The construction adapts the rotation identity for decorated face words in~\cite[Lemma~2.1]{XY}. One slot will carry a bilateral Cartan current. The pure relations in our algebra already include the entire shuffle kernel, so the pure face relation tested in the quadratic algebra in~\cite[Theorem~6 and \S12]{XY} would itself be zero here.

\paragraph{Rotating a word with one Cartan slot.}

In this construction index slots cyclically. Use a shortest zero-weight closed walk, with slots $0,\ldots,b$ where $b=g-1$, colours $i_r$ and edge weights $w_r$ from $r$ to $r+1$ cyclically. Set $\lambda_0=0$ and $\lambda_{r+1}=\lambda_r+w_r$. Here $i_{b+1}=i_0$, $\lambda_{b+1}=\lambda_0$. Locally, let $d_r$ count the arrows of weight $w_r$ from $i_r$ to $i_{r+1}$, and rotate the walk to make $d_b$ maximal. Take the offsets with this new starting point. Call an arrow resonant if its weight is the target offset minus the source offset. As in Section~\ref{critical}, equal-colour slots have distinct offsets, and no arrow between nonconsecutive slots is resonant. These two facts hold also with repeated weights.

For initial indices $(k_1,\ldots,k_b)\in\N^b$ put in slot zero $\Psi_{i_0}(z)$ and in slot $1\le r\le b$ place $e_{i_r,k_r}$. Use $x_{b+1}=x_0=z$ and let $x_r$ increment $k_r$ for $1\le r\le b$. These operations act on labelled words before evaluation in $Y$. In particular we never need an individual shift to be defined on a shuffle quotient. Put
\begin{equation}\label{edgeform}
 a_r=x_r-x_{r+1}+w_r,\qquad
 N_r=N_{i_r i_{r+1}}(x_r-x_{r+1})=a_r^{d_r}M_r,\qquad \sum_{r=0}^b a_r=0 .
\end{equation}
Multiply each ordering by the sign of the permutation of the raising slots relative to $1,\ldots,b$. In this convention the signed word with adjacent slots $u,v$ in arrow order equals the reversed signed word times $N_{i_ui_v}(x_u-x_v)$. This follows from the shuffle kernels for two roots, and from~\eqref{pe} for a pair containing the current. With no arrows between the colours the signed words agree, including the same-colour case by antisymmetry for two roots. These identities hold at all initial modes, hence also with polynomial decorations in the labelled shifts.

Let $W_r$ be the signed word in cyclically decreasing order $r,r-1,\ldots,r+1$, using every slot once. For each unordered pair of nonconsecutive slots with arrows $i_u\to i_v$, include one factor $N_{i_ui_v}(x_u-x_v)$ in $D_r$ if $v$ precedes $u$ in $W_r$. Thus $D_r$ is the product over these pairs, with one polynomial per pair regardless of multiplicity. Put $V_r=D_r W_r$. We claim
\begin{equation}\label{swap}
 N_s V_r=N_r V_s\qquad(0\le r,s\le b).
\end{equation}
For $r\ne s$, cut the decreasing order after slot $s+1$ and swap the two blocks. Each pair across the cut is swapped once. A pair initially in reverse arrow order needs its factor before the swap, while a forward pair contributes its factor afterwards. Among the cyclic edges the former occurs for $s$ and the latter for $r$. All other factors are accounted for by $D_r,D_s$, with internal pairs unchanged. This proves~\eqref{swap} without division.

We seek polynomial decorations $K_r$ such that $\sum_r K_rN_r=0$ and $K_b$ survives a suitable evaluation. If all $d_r=1$ we may take $K_r=\prod_{s\ne r}M_s$ by~\eqref{edgeform}. For example, for a triangle with single arrows of weight zero, write $X=e_{i_1,0}$, $Y'=e_{i_2,0}$ and $P=\Psi_{i_0}(z)$. Up to an overall sign the sum $\sum_{r=0}^b K_r V_r$ is
\[
 Y'XP-XPY'+PY'X.
\]
Multiplication by $z-x_1$ annihilates it, with the same identity at every pair of root indices. The next step allows arbitrary multiplicities.

\paragraph{A truncated polynomial calculation.}

\begin{lem}\label{block}
For the next calculation treat $a_0,\ldots,a_{b-1}$ as independent variables. In $V=\kk[a_0,\ldots,a_{b-1}]/(a_r^{d_r}:r<b)$ put $a_b=-\sum_{r<b}a_r$. If $d_b\ge\max_{r<b}d_r$, there is an element $P$ killed by $a_b^{d_b}$ whose class modulo $a_b^{d_b}V$ is nonzero.
\end{lem}
\begin{proof}
For $p,q\ge1$ and $A=\kk[x,y]/(x^q,y^p)$, multiplication by $T=x+y$ is nilpotent. Its number of Jordan blocks is $\dim A/TA=\min(p,q)$ by substitution of $y=-x$. Their average length is therefore $\max(p,q)$, so at least one block has length at most $\max(p,q)$.

Start with the first one-variable factor of $V$. Given a selected block for the sum of the variables so far, tensor it with the next factor. Both it and its invariant complement remain invariant under the new sum $T\otimes1+1\otimes y$. On the selected tensor product the two-factor calculation applies, with $q$ the old block length and $p$ the next exponent. Select a new block of length at most $\max(p,q)$. In the end we have a direct summand of length at most $\max_{r<b}d_r$. It is killed by $a_b^{d_b}$ and has zero intersection with $a_b^{d_b}V$ by invariance of the complement. Any nonzero element of the summand works.

\end{proof}

\paragraph{A test on the resonant line.}

Represent $P$ of Lemma~\ref{block} by a polynomial and write
$P a_b^{d_b}=\sum_{r<b}R_r a_r^{d_r}$ before truncation, with $a_b=-\sum_{r<b}a_r$. Define
\[
 K_b=P\prod_{s\ne b}M_s,\qquad
 K_r=-R_r\prod_{s\ne r}M_s\quad(r<b),\qquad
 H(z)=\sum_{r=0}^b K_r V_r .
\]
Use the substitution~\eqref{edgeform}. The identity $\sum K_rN_r=0$ and~\eqref{swap} give $N_0H(z)=0$. Since $N_0$ is monic in $z$ of degree $d=\deg N_{i_0i_1}>0$, the coefficient $H_h=[z^h]H(z)$ is a finite combination of $H_{h+1},\ldots,H_{h+d}$ with shifts in the root indices. The shifts here act on the family indexed by the initial root indices. To see the cutoff explicitly, put $d_*=\max_{0\le r\le b}\deg_z(K_rD_r)$, ignoring zero decorations, and let $v_r$ be the suffix after the current in $W_r$. Every term in $H_j$ has Cartan index at least $j-d_*$. Thus
\[
 j>M+d_*+\max_{0\le r\le b}\chi_{i_0}(\ch v_r)
 \quad\Longrightarrow\quad H_j\in U_M
\]
uniformly in the initial indices. Iterating the recurrence reaches this range for every $h\in\Z$.

Set every initial root index to zero. To prove independence of the $H_h$ for $h\ge0$, we adapt the restriction to a face line used in~\cite[\S6.4, proof of minimality following Lemma~6.5]{XY}. Put $\overline V=V/a_b^{d_b}V$, let $t$ be an indeterminate and set
\[
 \xi_0=t,\qquad \xi_{r+1}=\xi_r+w_r-a_r\quad(0\le r\le b)
 \quad\text{in }\overline V[t].
\]
Then $\xi_{b+1}=t$. Under $x_r=\xi_r$ every $N_r$ vanishes. Each $M_r$, each chord factor and each difference of two same-colour coordinates is a unit in $\overline V$. All are independent of $t$ and reduce to nonzero scalars modulo the nilpotent ideal of the $a_r$.

For $j\ge0$ take the $\overline V$-valued linear functional on free words supported on the order
\begin{equation}\label{line}
 e_{i_b,k_b}\cdots e_{i_1,k_1}p_{i_0}[h]\ \longmapsto\
     [t^h]\,t^j\prod_{r=1}^b\xi_r^{k_r}\quad (h\ge0).
\end{equation}
It is zero on all other words. We verify that it kills each defining relation in arbitrary word contexts.

Relations with two Cartans, the lowering kernel and~\eqref{pf} give zero. In~\eqref{mixed} the Cartan mode is negative and both other terms contain a lowering letter. For~\eqref{pe} the only possible contribution has the Cartan last with a neighbouring root of colour $i_1$. Its multiplier is $N_0$, which vanishes after substitution. Here multiplication by the current variable $z$ corresponds exactly to multiplication by $t$ before extracting the coefficient. This holds through the boundary $h=0$ because negative coefficients of the polynomial in~\eqref{line} are zero.

For a pure raising relation only a contiguous block of the descending chain can contribute. Evaluate its shuffle at the $\xi_r$ for this block. Every assignment other than the decreasing order puts some consecutive pair $r,r+1$ in increasing order and therefore contains the zero factor $N_r$. The single decreasing assignment has invertible kernel, by the chord and same-colour unit checks above. This also accounts for permutations of slots with repeated colours. Thus a shuffle relation makes the sum of the bare monomials for that order zero. Multiplying by the outside monomials and extracting as in~\eqref{line} preserves the equality.

Only $W_b$ ends in the current. Its decoration at the indicated coordinates is the class of $P$ times a unit, independent of $t$. Hence the functional of index $j$ takes $H_h$ to a fixed nonzero vector times $[h=j]$, including the permutation sign. These elements are linearly independent in $Y$ and all lie in $\ker\iota$. This handles in particular the exceptional triangle of Section~\ref{path}. As all finite spectral maps factor through $\iota$, the path construction and Section~\ref{bipartite} together give the equivalences of Theorem~\ref{raw}.

\section{An inverse limit of site doubles}\label{tower}

We now keep all site groups, including the groups at sites where both roots act by zero. This allows us to use the coproduct before imposing any moment relation. We prove Theorem~\ref{twhopf} in three steps, constructing the Hopf operations, computing the Hopf ideal, and testing the associative quotient.

\subsection{The Hopf operations}\label{hopfops}

The basis~$E_S t F_T$ of Section~\ref{matrix} gives compatible inclusions for finite sets of sites. In forming~$A_U$, the relations outside~$U$ are Hopf relations by~\eqref{cop} and the antipode formulas. First impose~$h_a=g_a$ there. The elements~$h_a g_a^{-1}$ are central, so this quotients the group ring in each basis summand. The remaining ideal is spanned by basis words with an outside root. Straightening a word can remove its last outside root only by a contraction at that site, now zero. Thus the basis of~$A_U$ uses~$S,T\subseteq U$ and all group monomials subject to the indicated identifications.

On right-ordered products the multiplication rule is
\begin{equation*}
 (x_\alpha d)(x_\beta d')=x_\alpha x_\beta\,T_\beta(d)d'\qquad(d,d'\in D)\,.
\end{equation*}
Use the notation~$\Delta_D,\mathsf S_D$ for the coproduct and antipode of~$D$.

Composition of the translations adds charges, giving associativity. Multiplication and inversion of current tuples give
\begin{equation*}
 (T_\alpha\widehat\otimes T_\beta)\Delta_D
    =\Delta_D T_{\alpha+\beta},\qquad
 \mathsf S_D T_\gamma=T_{-\gamma}\mathsf S_D\,.
\end{equation*}
The site coproduct splits charges additively and the site antipode preserves charge. The first identity therefore makes the coproduct multiplicative across~\eqref{twtranslate}, and the second makes the antipode a super antihomomorphism. The site counit vanishes in nonzero charge. Write~$\mathsf S$ for the site antipode. For a product~$xd$ of a site word and a Cartan coefficient, the left antipode identity contracts the site terms first in~$\sum \mathsf S_D(d_1)\mathsf S(x_1)x_2d_2$. The right identity contracts the Cartan terms first in~$\sum x_1d_1 \mathsf S_D(d_2)\mathsf S(x_2)$. Both give~$\varepsilon(x)\varepsilon(d)$.

A product at~$(U,L)$ uses the left input at~$(U,L+b_U)$ and the right input at~$(U,L)$. The antipode uses~$(U,L+b_U)$. The coproduct at~$(U,L),(V,M)$ uses~$(U\cup V,L+M)$, and the counit uses~$(\varnothing,0)$. These bounds also apply with passive tensor factors. The ordered basis and polynomial lifts in~$D$ give a dense space of finite expressions, so the operations and Hopf identities extend to the limit.

To see why the union suffices, take the site coproduct there. A site outside the union has both roots zero and equal groups in both targets. Thus its defining relations descend, and the Cartan convolution requires only the sum of the two bounds. These operations give the claimed Hopf structure on the complete Hausdorff inverse limit.

\subsection{The smallest closed Hopf ideal}

The pole orders can be compared after applying linear functionals. This avoids any assumption that the quotient has enough characters to separate its elements.

Let~$J$ be a closed Hopf ideal containing~\eqref{twmom}. Put $K_{U,L}=\ker(\Dbl_\infty\to W_{U,L})$ for the coordinate projection. As~$U,L$ vary, linear functionals through~$\Dbl_\infty/(J+K_{U,L})$ separate the quotient by~$J$ by closedness. Take an even such functional~$\ell$ and fix~$i$. At infinity the moments give the rational function
\begin{equation*}
 H(z)=\ell(\Psi_i(z))=\sum_{h=0}^L\ell(p_i[h])z^h
          +\sum_{a\in U(i)}\frac{\ell(R_a)}{z-t_a}\,.
\end{equation*}
The functional~$\ell\otimes\ell$ kills the closed coideal expression for~$\Delta J$. The group-like coproduct gives~$(\ell\otimes\ell)\Delta\Psi_i(z)=H(z)^2$. Applying the same functional to the coproducts of~\eqref{twmom} yields
\begin{equation*}
 H(z)^2-\sum_{a\in U(i)}\frac{\ell(g_a)^2-\ell(h_a)^2}{z-t_a}
       \in\kk[z]\,,
\end{equation*}
since~$\Delta R_a=g_a\otimes g_a-h_a\otimes h_a$ and the two groups agree at this level outside~$U$. The double-pole coefficient~$\ell(R_a)^2$ must vanish. This argument uses no multiplicativity of~$\ell$. Separation gives~$R_a\in J$ for every~$a$. The moments and closedness force all negative~$p$-modes into~$J$, and the antipode does the same for the negative~$q$-modes.

Modulo~$J$ the currents and their inverses can now be evaluated at scalars. Indeed their nonnegative parts become polynomials at each cutoff. The product bounds just proved give finite truncations for each product at a fixed output level. Coefficient identities modulo~$J$ therefore survive evaluation by closedness. For an arrow~$\alpha:i\to j$ and a site~$a$ of colour~$j$,~\eqref{twtranslate} gives
\begin{equation*}
 \Psi_i(z)E_a=N_{ij}(z-t_a)E_a\Psi_i(z),\qquad
 F_a\Psi_i(z)=N_{ij}(z-t_a)\Psi_i(z)F_a\,.
\end{equation*}
At~$z=t_a-w_\alpha$ the right sides vanish. Invertibility gives~$E_a,F_a\in J$. For a site of colour~$i$, the cleared exchanges with~$\Psi_j$ have left factor~$D_{ji}(z-t_a)=N_{ij}(t_a-z)$ and right factor one. Evaluation at~$t_a+w_\alpha$ again kills both letters.

Conversely, the closed ideal generated by~\eqref{kill} lies in the counit kernel. Every term of the coproduct of a negative Cartan mode has a negative index on at least one side. The antipode interchanges the two lists. The group differences and the indicated skew primitives satisfy the coideal and antipode conditions by the site formulas. Continuity gives a closed Hopf ideal, and it contains~\eqref{twmom}.

\subsection{The associative quotient}\label{twcycle}

For the associative quotient use the subset representation~\eqref{ops} on a finite active set~$U$, with $\zeta_a=b_a$, $G_i=1$ in~\eqref{vac} and~$L$ sufficiently large. The vacuum values of~$g_a,h_a$ are~$2b_a,b_a$ on~$U$ and~$1,1$ elsewhere. The auxiliary groups have vacuum value one. For all groups, including the outside ones, use the characters~$\rho_b$ of Section~\ref{matrix} on occupied states. The outside roots act by zero. Give~$\Psi_i$ the eigenvalues~\eqref{factors} and~$Q_i^+$ their reciprocals. These nonzero rational functions and their inverses have a common upper bound over the finitely many states, giving continuity. The occupation changes give~\eqref{twtranslate}. The residue computation of Section~\ref{matrix} verifies every moment~\eqref{twmom}, and~each $R_a$ for $a\in U$ acts invertibly since its diagonal entries are $b_a\prod_{b\in S}q_{ab}\ne0$ for all $S\subseteq U$.

For~\eqref{twmaps} each sum reduces at~$U$ to the sites in~$U(i)$. The cleared exchanges follow from~\eqref{twtranslate}. Let~$P$ be a shuffle, and choose a subset~$S$ of the prescribed colours with coordinates~$t_S$. The coefficient on~$E_S$, or on the decreasing product of the~$F_a$ for~$a\in S$, is
\begin{equation*}
 \frac{P(t_S)}{\prod_{a<b,\ a,b\in S}\kappa_{ab}}\,.
\end{equation*}
Repeated sites give zero. Sorting an inversion~$b,a$ for~$a<b$ multiplies by~$-q_{ba}=\kappa_{ba}/\kappa_{ab}$, also for the reversed lowering word. Summing assignments gives the formula and proves descent. The evaluations are Zariski dense for each dimension vector. Choose sites separately in each colour before sorting the resulting set. Each successive choice has infinitely many possibilities, so density follows by induction on the number of variables.

The moments~\eqref{twmom} impose the remaining mixed relation. To check continuity, fix~$U,L$ and a suffix~$v$ in~\eqref{cutoffs}. Each surviving site term of~$v$ has site charges whose sums by colour are~$\ch v$. Moving~$\Psi_i(z)$ right through this term gives a series of upper degree at most~$L+\chi_i(\ch v)$ at right Cartan level~$L$ by~\eqref{twtranslate}. This bound survives arbitrary left prefixes since the right input of a product needs only level~$L$. The quotient is complete. Along a countable cofinal sequence of cutoffs, one can adjust successive representatives of compatible classes by elements of~$J_{\rm mom}$ so their differences lie in the preceding projection kernels. The resulting sequence converges in~$\Dbl_\infty$. This proves the extension. The finite representations just constructed separate both pure halves by the vacuum and full-subset coefficients of Section~\ref{matrix} and the density of the allowed lists.

\subsection{Scalar tests on the moment quotient}\label{towerloss}

We first compare $\ker\theta$ with $\mathcal K$. The active-set representations above work with arbitrary scalar polynomials $G_i$ with nonzero site residues, provided no $G_i$ is identically zero. Use the same group actions, the resulting residues and the state currents~\eqref{factors} with their reciprocals. The finitely many nonzero rational functions and their inverses have a common upper bound. These representations suffice to detect every element outside $\mathcal K$. Indeed the restricted family in Theorem~\ref{gap} uses sites in $\Sigma$. In fact even when $g<\infty$ the restriction does not change the common kernel. For fixed counts, $L$ and a matrix entry, evaluation uses a single finite lift by the bound in Section~\ref{finite-tests}. The entries are rational in the coordinates and the coefficients of $G_i$, regular on admissible lists with the stipulated nonzero residues. The tuples in $\Sigma$ are dense as in Proposition~\ref{finiteordered}. Increasing $L$ and padding the polynomials with zero coefficients preserves the specialised map on the dense image of $Y$, hence on $\YY$. We can therefore perturb a zero polynomial at an absent colour to a nonzero polynomial while retaining any given nonvanishing entry. Thus $\ker\theta\subseteq\mathcal K$.

We prove the reverse inclusion by induction on the number of sites occurring in a word. At a given support the scalar tests impose divisibility of the Cartan numerators. The exchange relations convert each failure of divisibility into terms supported on more sites. We need this argument only on $\theta(\YY)$.

Fix a finite active set $U$. Project to the inverse limit over $L$ at this $U$, and divide by the closed ideal generated by the projected moments. Write $M_U$ for the resulting complete algebra. The product bounds in Section~\ref{hopfops} work at fixed $U$ and the completeness argument of Section~\ref{twcycle} applies verbatim. The projection from $\Dbl_\infty$ before taking this quotient is onto, since a compatible sequence can be lifted along a cofinal sequence of larger active sets using the ordered basis, keeping the group monomials and lifting each finite root word on $U$. More explicitly, in each group monomial use $g_a$ for the common group outside $U$ and keep the same representative at every larger set. This gives a linear section compatible with the Cartan truncations. For any finite $V\subseteq\Sigma$, take the lift at $U\cup V$ and project it to $V$. The projected closed moment ideal therefore has closure equal to the local closed ideal. To prove that a class in $\Dbl_\infty/J_{\rm mom}$ is zero, it suffices to prove vanishing in all $M_U$. Indeed a representative then belongs to $J_{\rm mom}+K_{U,L}$ for every $U,L$, hence to $J_{\rm mom}$ by closedness.

For $A\subseteq U$ put $P_i^A(z)=\prod_{a\in A(i)}(z-t_a)$. In particular $P_i^U=P_i$. Define
\[
 H_{A,L}=\kk[p_i[h]: i\in I,\ 0\le h\le L][r_a:a\in A],
 \qquad H_A=\varprojlim_{L\in\N} H_{A,L} .
\]
The transitions kill excess $p$-modes and fix the independent variables $r_a$. The degree in the $r_a$ need not be bounded uniformly in $L$. For instance, if $a\in A$ then $\sum_{h\ge0}p_i[h]r_a^h$ belongs to $H_A$. The evaluation $H_A\to M_U$ sends $r_a$ to $R_a$ and $p_i[h]$ to the indicated Cartan modes. It is defined by continuity since the $R_a$ commute with one another and have charge zero. Use the same notation for an expression and its image when no confusion can arise. Set
\begin{equation}\label{numerators}
 W_i^A(z)=P_i^A(z)\sum_{h\ge0}p_i[h]z^h
        +\sum_{a\in A(i)}r_a\,\frac{P_i^A(z)}{z-t_a}.
\end{equation}
In $M_U$ the moment equations give $W_i^U=P_i^U\Psi_i$. These series are polynomials at each vector-space cutoff. For $0\ne D_*(z)\in\kk[z]$ write $\operatorname{rem}_{D_*}$ for the remainder on division by $D_*$ normalised to be monic. Take remainders at each vector-space level and then pass to the limit. The remainder is zero for constant $D_*$. This operation commutes with multiplication on either side by a fixed element, by continuity.

\begin{lem}\label{supportform}
The image of each $\theta(x)$, $x\in\YY$, in $M_U$ is a finite sum of terms
\begin{equation}\label{supportword}
 Xh,\qquad X=\prod_{a\in A}X_a,\qquad
 X_a\in\{E_a,F_a,E_aF_a,F_aE_a\},\qquad h\in H_A ,
\end{equation}
in a fixed site order, including the empty product.
\end{lem}
\begin{proof}
Expand the ordered tensor for $x$ at the sites in $U$. Repetitions vanish in each pure block, so only finitely many raising and lowering subsets occur. Move the Cartans to the right of a lowering subset $B$ by~\eqref{twtranslate}. For colour $i$ the multiplier $\prod_{b\in B}\Phi_{i,c(b)}(z-t_b)^{-1}$ has upper degree $-\chi_i(\dd(B))$. At level $L$ only input indices at most $L-\chi_i(\dd(B))$ can contribute, exactly the bound in~\eqref{ordlim}. Replace negative Cartan modes by their moments. Thus for each pair of subsets the right coefficient is an element of $H_U$, computed by compatible polynomial substitutions at each level.

Group the root letters by site using the scalar exchanges at distinct sites. At each site outside their support whose $r_a$ occurs in a coefficient monomial, take out one factor $r_a$ and use $R_a=E_aF_a+F_aE_a$. This grouping by additional support commutes with killing high positive Cartan modes. It yields~\eqref{supportword} even for the completed coefficients.
\end{proof}

\subsection{Increasing the support}\label{supportstep}

Suppose $x\in\mathcal K$. Combine terms in~\eqref{supportword} with the same $X$. Suppose inductively that all remaining terms have at least $m$ sites, starting with $m=0$. Fix $A$ of size $m$ and activate just the sites in $A$ in the representations of Section~\ref{twcycle}, with arbitrary nonzero polynomials $G_i$ and nonzero site residues. They factor through $M_U$ since all roots outside $A$ act by zero. Only support $A$ remains. Each word $X$ there has a unique input and output subset. At a site the four words $E_a,F_a,E_aF_a,F_aE_a$ realise respectively the transitions $0\to1,1\to0,1\to1,0\to0$, with nonzero coefficients. Thus each word occupies its own matrix entry. If $T$ is its input subset, $h$ vanishes at all specialisations given by
\begin{equation}\label{divchart}
 W_i^A(z)=D_i^{A,T}(z)G_i(z),\qquad
 D_i^{A,T}(z)=\prod_{a\in A\setminus T}D_{i,c(a)}(z-t_a)
              \prod_{a\in T}N_{i,c(a)}(z-t_a).
\end{equation}
This follows from~\eqref{factors} on $T$, since $h$ acts first.

\begin{lem}\label{remainder}
Such an $h$ belongs to the ideal in $H_A$ generated by the coefficients of $\operatorname{rem}_{D_i^{A,T}} W_i^A$ for all $i$.
\end{lem}
\begin{proof}
Write $D_*=D_i^{A,T}$ for a fixed colour, normalising it to be monic for division. For sufficiently large $L$ the coefficients of $W_i^A$ through degree $L+|A(i)|$ give linear coordinates in place of the $p_i[0],\ldots,p_i[L]$ and $r_a$ for $a\in A(i)$. The polynomial quotient by $P_i^A$ recovers $\sum_{h=0}^L p_i[h]z^h$, and
\[
 r_a=W_i^A(t_a)/(P_i^A)'(t_a)\qquad(a\in A(i)).
\] Division by $D_*$ now gives new coordinates consisting of its remainder and the quotient through degree $L+|A(i)|-\deg D_*$.

The transition sets $p_i[L]$ to zero. It sends the whole polynomial~\eqref{numerators} to its lower-level version. Uniqueness of division shows that it preserves all remainder coordinates and all lower quotient coordinates, and kills the highest quotient coordinate. Use a cofinal range of $L$ so that these assertions apply in every colour.

At each such level the subspace with all remainder coordinates zero is parametrised by the quotient polynomials. The requirements $G_i\ne0$ and $G_{c(a)}(t_a)\ne0$ for $a\in A$ in~\eqref{divchart} define a dense open subset of this space, since the $D_i^{A,T}$ do not vanish at sites of their own colour. To test a point there we may take the matrix cutoff larger than $L$. The current on the chosen input $T$ still has upper degree at most $L$, even if another state requires a larger bound. Thus the projection of $h$ to level $L$ vanishes when all remainder coordinates are zero. In each of its monomials take out one copy of the first remainder variable occurring, using a fixed order of the finitely many such variables. This operation commutes with killing the highest quotient coordinates. The resulting coefficient polynomials give compatible elements of $H_A$, so the representation of $h$ in the indicated ideal is a finite sum even in the limit.
\end{proof}

Fix a colour $i$ with $\deg D_i^{A,T}>0$ and put $D_*=D_i^{A,T}$. In $M_U$ we claim that
\begin{equation}\label{largest}
 \operatorname{rem}_{D_*}(XW_i^U)=0 .
\end{equation}
For each site contributing a nonconstant factor to $D_*$, take the rightmost letter of $X$ at that site. It is $F_a$ at an occupied input and $E_a$ at an empty input. Move all selected letters to the right end of $X$ by exchanges at distinct sites. When the respective factor is nonconstant,~\eqref{twtranslate} and the absence of opposite arrows give
\[
 F_a W_i^U=N_{i,c(a)}(z-t_a)W_i^U F_a,\qquad
 E_a W_i^U=D_{i,c(a)}(z-t_a)W_i^U E_a .
\]
Passing the selected letters successively across $W_i^U$ extracts the entire product $D_*$, including any repeated factors. This proves~\eqref{largest}.

By admissibility $P_i^{U\setminus A}$ is coprime to $D_*$. Take $e(z)P_i^{U\setminus A}(z)\equiv1\bmod D_*$. Multiply the identity
\[
 W_i^U=P_i^{U\setminus A} W_i^A+
           \sum_{a\in U(i)\setminus A(i)}R_a\,\frac{P_i^U}{z-t_a}
\]
by $e(z)X$ on the left and take remainders. We obtain
\begin{equation}\label{liftrem}
 X\operatorname{rem}_{D_*} W_i^A
   =-\sum_{a\in U(i)\setminus A(i)}XR_a\,
        \operatorname{rem}_{D_*}\left(e(z)\frac{P_i^U(z)}{z-t_a}\right).
\end{equation}
Every remainder on the right is scalar. Apply Lemma~\ref{remainder} and multiply these coefficient identities on the right by the corresponding elements of $H_A$. Expanding each new $R_a$ replaces $Xh$ by terms of strictly larger support. At full support the right side is empty. Induction proves vanishing in $M_U$, and closedness gives $x\in\ker\theta$. This proves $\ker\theta=\mathcal K$. The remaining assertions of Theorem~\ref{twhopf} follow from Theorems~\ref{gap} and~\ref{first}.

\section{Higher derivatives in the common kernel}\label{jets}

We prove Theorem~\ref{jetthm}. The width of a layer controls the order to which its neighbours can move together while still cancelling a pole. To separate the resulting coefficients from a closed two-sided ideal we need a module on which all balanced coefficients act by zero.

\subsection{The exact order of cancellation}

Use the layer notation of~\eqref{jetdef}. On a state of~\eqref{factors}, a site of colour $i$ at $t$ contributes to the product in~\eqref{jetdef} a denominator $h+\delta_i u$, where $h=z-t$. Up to a sign, its own numerator is the product of the factors $h+\delta_j u$ over all successors $j$ if empty and over all predecessors $j$ if occupied. A single neighbour with $\delta_j=\delta_i$ suffices for exact cancellation. The only cases without one are
\[
\begin{array}{c|cccc}
 \text{site and input} & A\ \text{empty} & B\ \text{occupied}
                 & C\ \text{empty} & D\ \text{occupied}\\ \hline
 \text{number of factors} & |B|&|A|&|D|&|C| .
\end{array}
\]
In each of these cases substitution $h=-\delta_i u$ gives zero modulo $u^q$. Monic division cancels the denominator over $\kk[u]/(u^q)$. This works site by site, so the full eigenvalue is polynomial in $z$ modulo $u^q$. Hence $J_{r,s}\in\mathcal K$ for $r<q$.

Conversely, take a single site at $t\ne0$ in a case realising the minimum $q$. For $r\ge q$ choose one colour $j$ on the opposite side of the shift, so $\delta_j=1-\delta_i$. Put $G_j(z)=(z-t)^{r-q}$ and take all other $G$'s equal to one. The site's residue is nonzero and a sufficiently large $L$ permits this choice. Up to sign the product on this state is
\[
 \frac{(h+(1-\delta_i)u)^r}{h+\delta_i u}.
\]
Its coefficient of $u^r$ is $\pm1/h$, with nonzero coefficient $\pm t^{s-1}$ at $z^{-s}$ for every $s\ge1$.

\subsection{Separating the derivatives modulo the balanced ideal}

Work over $R=\kk[\epsilon]/(\epsilon^2)$. Extend Lemma~\ref{vaclem} to this ring by the same coefficient calculations, which require only scalar linearity and the upper bounds. Choose a colour $j\in B$, a polynomial $H\in\kk[z]$ and $t\in\kk$. Use
\[
 B_x(z)=\frac{\epsilon}{z-t},\qquad B_y(z)=z-t,\qquad
 B_j(z)=H(z),\qquad B_i(z)=1\quad(i\notin\{x,y,j\}).
\]
In $\sph\otimes R$ the subspace $\epsilon\sph_{>0}$, with $\sph_{>0}=\bigoplus_{|\dd|>0}\sph_{\dd}$, is a submodule. Only lowering from degree one to zero needs checking. For colour $x$ the coefficient contains $\epsilon^2$ and for every other colour the residue of a polynomial vanishes. Stability under the completion follows by continuity on the discrete module. Put $V=(\sph\otimes R)/(\epsilon\sph_{>0})$. Its degree-zero subspace is still $R$.

All arrow weights are zero. On each nonempty offset slice of a balanced multiplicity function, following successors must pass through $x$ and $y$. In particular the support contains both at the same offset. On the vacuum two or more occurrences of $x$ annihilate the product. With one occurrence the factor from $y$ cancels its pole, leaving a polynomial. On positive degrees every state current product with an $x$ factor has coefficients divisible by $\epsilon$ by~\eqref{vacaction}, hence acts by zero in $V$. Thus all balanced negative coefficients annihilate $V$. The annihilator is a closed two-sided ideal, being the intersection of the kernels of the continuous orbit maps, so it contains $I_{\rm bal}$.

The product defining~\eqref{jetdef} on the vacuum equals $\epsilon(z-t)H(z)/(z-t+u)$. Consequently for $r\ge1$,
\[
 J_{r,s}\,1=(-1)^r\epsilon\,[z^{-1}]_\infty
                      \frac{z^{s-1}H(z)}{(z-t)^r}.
\]
For $r=s=1$ and $H=1$ this gives $-\epsilon\ne0$. In any finite linear relation modulo $I_{\rm bal}$ take the largest order $r_0$ occurring and put $H(z)=(z-t)^{r_0-1}$. Every smaller order gives zero, and the remaining values are $(-1)^{r_0}\epsilon t^{s-1}$. Varying $t$ forces all coefficients of order $r_0$ to vanish. Descending in $r_0$ proves the asserted independence.

\section{The lowest bidegrees of the common kernel}\label{edge}

We prove Theorem~\ref{edgethm}. We first isolate the degrees in which a relation can occur. For distinct weights within parallel bundles we show that at the lowest negative degree the only possible ordered terms of a relation consist of raisings followed by Cartans. A change of the Cartan series then removes the compulsory empty sites from the test for such a term.

\subsection{Homogeneous projections and generators}

All defining relations and all $U_M$ are homogeneous in the two colour degrees of Section~\ref{minimal-intro}. At each level every vector is a finite sum of homogeneous vectors. The corresponding projections on $\YY$ are continuous, and summing over finite sets of degrees recovers each element in the limit. In particular the projection onto degree $(0,0)$ is the continuous augmentation. For any prescribed output degree the product uses just the finitely many splittings of this degree, by density and continuity.

The ideal $\mathcal K$ is also homogeneous in this sense. For $\alpha_i,\beta_i\in\kk^\times$ rescale $e_{i,r},f_{i,r},p_i[h]$ by $\alpha_i,\beta_i,\alpha_i\beta_i$, respectively. These rescalings preserve the defining relations, the cutoffs and~\eqref{rec}. They rescale each $R_a$ by a unit and hence preserve the spectral kernels. At any fixed level the projection of a rescaled vector is a finite polynomial in the parameters. Interpolation over the infinite field shows that each of its homogeneous components lies in the projection of $\mathcal K$ if the vector belongs to $\mathcal K$. Closedness gives the assertion in the limit.

Consequently a family of homogeneous relations generates $\mathcal K$ as a closed two-sided ideal if and only if its images have dense linear span in each bidegree of~\eqref{indecomposables}. Necessity follows by taking the augmentation of both multipliers. For sufficiency let $J$ be the closed ideal of the proposed generators and induct on $p+q$. The projection of $\mathfrak m\mathcal K+\mathcal K\mathfrak m$ to $(p,q)$ lies in $J$ by the induction hypothesis, since one factor has strictly positive total degree. The same holds for its closure by continuity. Density in the quotient and closedness of $J$ give $\mathcal K_{p,q}\subseteq J$. Finite sums of these components are dense in $\mathcal K$. In particular, in discrete bidegrees a basis of the quotient gives the required independent classes.

\begin{lem}\label{cyclein}
If $\mathcal K_{\mathbf p,\mathbf q}\ne0$, there is a nonempty zero-weight closed walk whose vector of colour counts is bounded componentwise by both $\mathbf p$ and $\mathbf q$.
\end{lem}
\begin{proof}
Apply the matrix-entry argument of Section~\ref{entrytests} to a nonzero homogeneous relation. A block of minimal lowering dimension $\mathbf b$ and raising dimension $\mathbf a$ has Cartan counts $\mathbf l=\mathbf p-\mathbf a=\mathbf q-\mathbf b$. For some admissible choice of the two lists its polarisation $F$ is nonzero, by density at a level detecting this block. It satisfies~\eqref{probef}. Some $L_S$ is nonzero by the Laurent monomial argument of Lemma~\ref{small}. Its ideal is proper, so Lemma~\ref{tree} supplies a cycle of distinct slots. Its colour counts are at most $\mathbf l$.
\end{proof}

In particular $\min(p,q)\ge g$ is necessary. Suppose henceforth that $g<\infty$ and that parallel weights are distinct. In degree $(g+n,g)$ an element of $\mathcal K$ is determined by its ordered part without lowerings. Indeed, if this part vanishes, a minimal nonzero block has $|\mathbf b|>0$, and the same proof would give a walk of length at most $g-|\mathbf b|$.

\subsection{Removing the compulsory sites}\label{forced}

Fix $\dd\in\N^I$ with $|\dd|=n$ and let $\mathbf t$ denote $d_j$ variables $t_a$ of each colour $j$, viewed as site coordinates. The space of possible ordered terms with these raisings, $g$ Cartans and no lowerings is
\[
 \mathcal H_{\dd}=\varprojlim_M
 \bigl(\sph_{\dd}\otimes \kk[p_i[h]:i\in I,\ h\le M]_g\bigr),
\]
where the subscript means polynomial degree. For $H\in\mathcal H_{\dd}$ write $H(\mathbf t;B)$ for evaluation on the variables and on current series $B_i$ bounded above. Use this notation also for additional polynomial variables in the coefficients. Define
\[
 b_i^{\dd}(z)=\prod_a
 \frac{D_{i,c(a)}(z-t_a)}{(z-t_a)^{[i=c(a)]}},
 \qquad (\mathcal T_{\dd}H)(\mathbf t;B)
       =H(\mathbf t;b^{\dd}B),
\]
with the product over all the variables and componentwise multiplication of series.

This substitution is a continuous linear automorphism of $\mathcal H_{\dd}$. Indeed, $\sph_{\dd}$ is stable under multiplication by $\mathcal P_{\dd}$. In a shuffle word, multiply its labelled monomial by the colour-symmetric polynomial before summing over assignments. Each term is again a word with nonnegative mode indices. Both $b_i^{\dd}$ and its reciprocal have expansions at infinity with colour-symmetric polynomial coefficients and fixed upper bounds, since the leading coefficients are signs. For either multiplier $b$, at output level $M$ the substitution
\[
 p_i[h]\longmapsto\sum_{r\le M}[z^{h-r}]_\infty b(z)\,p_i[r]
\]
has finitely many summands and kills $h>M+\deg_\infty b$. This proves continuity, and the reciprocal substitutions are inverse by coefficient multiplication.

For $C\in\mathfrak W_g$ write
\[
 D_C(X)=\prod_{i,\lambda}\Psi_i(X+\lambda)^{m_C(i,\lambda)} .
\]
For $P\in\sph_{\dd}[X]$ let
\begin{equation}\label{edgelift}
 \mathcal R_{C,\dd}(P)
 =\mathcal T_{\dd}^{-1}\!\left([X^{-1}]_\infty
                     P(\mathbf t,X)D_C(X)\right)
 = [X^{-1}]_\infty
   \frac{P(\mathbf t,X)D_C(X)}{\prod_a U_{C,c(a)}(X-t_a)} .
\end{equation}
Here all shuffle coefficients stand to the left of the Cartan modes in~\eqref{ordlim}. The fraction is expanded at infinity. This is an equality of ordered tensors, with no division by an element of $\YY$. The second equality follows by substitution. In particular $X$ in~\eqref{boundary} is a polynomial parameter for relations, not an extra generator of $Y$.

\begin{lem}\label{forcedlemma}
The sum of the maps~\eqref{edgelift} over $C,\dd$ with $|\dd|=n$ is an isomorphism onto $\mathcal K_{g+n,g}$.
\end{lem}
\begin{proof}
First each displayed lift belongs to $\mathcal K$. In a scalar matrix a nonzero transition must add a list $A$ of counts $\dd$ disjoint from the occupied subset $S$. By the word evaluation after~\eqref{factors} its entry is the evaluation of the tensor at $t_A$ and the current on $S$, times $K(A,S)$. Removing $A$ from the site list divides that current by $b^{\dd}$ at $t_A$. Thus the entry is obtained by evaluating the transformed tensor on the remaining list with the same polynomials $G_i$ and occupied set $S$. We may increase its cutoff. The transformed tensor vanishes by Theorem~\ref{first}. This argument includes every choice of spectator occupations.

Conversely take a relation and let $H$ be its no-lowering block with raising counts $\dd$. Test the entry from the vacuum to $A$ with arbitrary additional empty sites. Lowerings annihilate the vacuum and the entry sees only $H$. Consequently $\mathcal T_{\dd}H$, evaluated at $t_A$, vanishes on all vacuum tests of the remaining list. For fixed remaining sites and fixed degrees of $G_i$, this identity holds first on the open set where the union is admissible and all residues are nonzero. It extends to all $\mathbf t$ and polynomial parameters by polynomial identity, since the remaining vacuum functions are independent of $A$ and the transformed expression uses a finite level. Here one chooses $L$ sufficiently large before varying the parameters.

Apply any linear functional on $\sph_{\dd}$ to $\mathcal T_{\dd}H$, coefficientwise at each level. The resulting scalar Cartan tensor of degree $g$ vanishes on the empty-state tests. The proof of Section~\ref{critical} uses just these tests with all polynomial parameters, so the tensor belongs to
\[
 W_g=\mathcal K\cap\widehat C_g
     =\bigoplus_{C\in\mathfrak W_g}\bigoplus_{s\ge1}\kk Z_{m_C,s}.
\]
To see why this gives an algebraic tensor product, we show that a single cutoff detects all of $W_g$.

In the independence argument~\eqref{anchor}, for each colour $j$ the values of the polynomials $H_j$ are needed only at the finitely many relative offsets $t+\nu-\lambda$ from our representatives. Choose $M_0$ so large that interpolation at each such set is possible in degree at most $M_0$, uniformly in $t$. The perturbation $1/(z-t)$ has negative upper degree. The same argument therefore proves injectivity of $W_g$ at level $M_0$, for all $s$ simultaneously. The transformed tensor at that level has coefficients in some finite-dimensional $E\subseteq\sph_{\dd}$. Every functional killing $E$ yields a tensor of $W_g$ vanishing at $M_0$, hence zero. It follows at every level that all coefficients lie in $E$. Taking the coordinates in a basis of $E$ now gives $\mathcal T_{\dd}H\in\sph_{\dd}\otimes W_g$.

Subtracting the resulting lifts for all $\dd$ leaves a relation with zero no-lowering part. It vanishes by Lemma~\ref{cyclein} and the minimal-block argument following it. Independence follows from invertibility of $\mathcal T_{\dd}$ and the basis of $W_g$.
\end{proof}

\subsection{The two actions and the topology}

For $P\in\sph_{\dd}[X]$ and $R\in\sph_{\mathbf a}$ use the ordinary shuffle product extended over $\kk[X]$. In the $C$ summand write
\[
 (U_C R)(\mathbf t,X)=R(\mathbf t)\prod_{a} U_{C,c(a)}(X-t_a),
 \qquad
 (V_C R)(\mathbf t,X)=R(\mathbf t)\prod_{a} V_{C,c(a)}(X-t_a)
\]
using the variables of $R$. Omitting the count vector on $\mathcal R$, the two actions are
\begin{equation}\label{bimodule}
 \begin{aligned}
 E(R)\mathcal R_C(P)&=\mathcal R_C\big((U_C R)\star P\big),\\
 \mathcal R_C(P)E(R)&=\mathcal R_C\big(P\star(V_C R)\big).
 \end{aligned}
\end{equation}
For the first equality use~\eqref{edgelift} and supply the missing denominator for the new variables. For the second, moving a current $\Psi_i(z)$ to the right of a raising letter of colour $j$ and variable $t$ contributes $\Phi_{ij}(z-t)$ by~\eqref{pe}. The expansion is justified as in Lemma~\ref{span}. On the walk the product of these ratios is $V_{C,j}(X-t)/U_{C,j}(X-t)$. The calculation applies to labelled words and the multipliers are symmetric within colours, so summing the labelled splits gives~\eqref{bimodule}.

Ordinary reversal $\omega$ exchanges $e_{i,r}$ and $f_{i,r}$ and fixes $p_i[h]$. It preserves the relations with reversed multiplication. On a fixed charge $\gamma$ it is continuous in both directions. In fact the suffix charge $\ch v$ at a Cartan letter becomes $\ch v-\gamma$, so reversal maps the charge-$\gamma$ part of $U_{M+d(-\gamma)}$ into $U_M$ by Section~\ref{main}. It also reverses each finite spectral quotient and its localisation, fixing $R_a$ and $s_a$. Thus on each fixed bidegree it preserves the kernel up to exchange of degrees. This proves the other isomorphism of~\eqref{boundary} and interchanges the two actions. We need no extension of reversal to arbitrary infinite sums of charges.

\paragraph{The topology along a boundary.}
At each fixed $n$ the spaces in~\eqref{boundary} are discrete by the cutoff $M_0$ in Lemma~\ref{forcedlemma}, continuity of the substitution and finiteness of the possible $\dd$. We describe also the topology when $n$ varies. For a polynomial family $(P_{C,\dd})$ put
\begin{equation}\label{depths}
 \nu_U(C,\dd)=\sum_j d_j\deg U_{C,j}-\deg_X P_{C,\dd},
 \qquad
 \nu_V(C,\dd)=\sum_j d_j\deg V_{C,j}-\deg_X P_{C,\dd},
\end{equation}
with value $+\infty$ for a zero polynomial. The subspace of $\mathcal K$ with negative degree $g$ consists precisely of the families for which only finitely many indices have $\nu_U\le R$ for each integer $R$. Neighbourhoods of zero are given by $\nu_U>R$ at every index. For positive degree $g$, in the reversed coordinates use $\nu_V$.

To prove this, polarise~\eqref{edgelift} in $g$ slots of fixed colours $c_l$. Its terms are the averages, over assignments of matching colours, of
\[
 [X^{-1}]_\infty
 \frac{P_{C,\dd}(\mathbf t,X)}{\prod_a U_{C,c(a)}(X-t_a)}
 \prod_{l=1}^g f_l(X+\lambda_l),
\]
where $\lambda_l$ are the assigned offsets. At upper bounds $M_l$ on the $f_l$ a term vanishes if $\nu_U>1+\sum_l M_l$. Conversely the tuples of differences $(\lambda_l-\lambda_1)_l$ distinguish all representatives and assignments. Indeed a colour-preserving translation of a finite nonempty configuration is trivial, and a shortest walk has no repeated colour-offset pair. Interpolate an indicator of any chosen tuple by a polynomial in $z_l-z_1$. Fix a common bound $h_0$ on its degree in each slot over the finitely many choices. If
\[
 \nu_U\le1+\sum_l M_l-gh_0,
\]
choose $h_l\le M_l-h_0$ with $\sum_l h_l=\nu_U-1$. Evaluate the polarisation on the indicator times $\prod_l z_l^{h_l}$. Only the chosen assignment contributes. Its value is the leading coefficient of $P_{C,\dd}$ in $X$ times a nonzero scalar. This detects the term even in the presence of all the other representatives.

In raising order $M_l=M$. In reversed order the same tensor has a lowering suffix of counts $\dd$, so $M_l=M-\chi_{c_l}(\dd)$ by~\eqref{ordlim}. The sum of the $\chi_{c_l}(\dd)$ is $\sum_jd_j(\deg V_{C,j}-\deg U_{C,j})$. These bounds give exactly the stated neighbourhoods up to cofinality. At a level there are only finitely many nonzero homogeneous components, and conversely any family with the stated finiteness condition sums in the closed kernel. This proves the description.

\subsection{Minimal classes and their ranks}\label{edgefree}

The homogeneous projection of a closure in~\eqref{indecomposables} adds no vectors at a fixed boundary bidegree, by discreteness. Lemma~\ref{cyclein} implies that only pure raisings can multiply a relation to give negative degree $g$. The pure raising algebra is generated in one slot. Thus for each $C,\dd$ the corresponding summand of $\mathcal Q(\mathcal K)_{g+|\dd|,g}$ is
\begin{equation}\label{edgequot}
 \frac{\sph_{\dd}[X]}
 {\displaystyle\sum_{j:d_j>0}
 \left((U_C\sph_{\ee_j}[X])\star\sph_{\dd-\ee_j}[X]
       +\sph_{\dd-\ee_j}[X]\star(V_C\sph_{\ee_j}[X])\right)} .
\end{equation}
Products of subspaces mean linear spans. This formula gives the $\kk[X]$-module structure for the chosen representatives.

Make the simultaneous change of variables $t_a=X+y_a$. All shuffle kernels depend only on differences. On labelled monomials the substitution and its inverse are polynomial changes of variables over $\kk[X]$ preserving the shuffle spaces. The two factors for a single new variable become $U_{C,j}(-y)$ and $V_{C,j}(-y)$. Hence~\eqref{edgequot} is $\kk[X]\otimes_\kk W_{C,\dd}$, where $W_{C,\dd}$ denotes the quotient at $X=0$.

Here is a finite bound on $\dim W_{C,\dd}$. Fix a word of colours $i_1,\ldots,i_n$ with counts $\dd$. To a monomial $\prod_h y_h^{r_h}$ associate the shuffle of the corresponding letters in this order, and extend linearly to all polynomial decorations. The word maps to zero in $W_{C,\dd}$ for every multiple of
\[
 R_h=U_{C,i_h}(-y_h)\prod_{l<h}N_{i_hi_l}(y_h-y_l)
 \qquad(1\le h\le n).
\]
Indeed the factors in the product permit moving slot $h$ to the far left by the two-letter identity of Section~\ref{matrix}. It then has the required $U$ factor. This uses labelled slots before shuffling, without any action of individual $y_h$ on the quotient. Each $R_h$ has unit leading coefficient as a polynomial in $y_h$ over the preceding variables. Division in descending order of $h$ bounds the spanning monomials by
\[
 0\le r_h<\deg U_{C,i_h}+\sum_{l<h}a_{i_hi_l}.
\]
A zero upper bound kills that word. The finitely many colour words span, proving finite freeness.

When $|\dd|=1$ the denominator of~\eqref{edgequot} is the ideal $(U_{C,j}(X-t),V_{C,j}(X-t))$. B\'ezout's identity in $\kk[Y_0]$ gives precisely the ideal of $G_{C,j}(X-t)$. At this bidegree the only products from $I_{\rm Car}$ are also left and right multiples of $\mathcal K\cap\widehat C_g$ by one raising letter, since $\mathcal K_{g,g}=\mathcal K\cap\widehat C_g$. This proves~\eqref{firstmixed} and finishes Theorem~\ref{edgethm}. A root $\rho$ of multiplicity $h$ in $G_{C,j}$ contributes the first $h$ Taylor coefficients in $Y_0-\rho$, by the Chinese remainder theorem. Thus multiplicity records precisely the orders $0,\ldots,h-1$ in this quotient.

\paragraph{The eighteen families for local $\mathbb P^2$.}
For each of the six walks in~\eqref{plane}, begin at the colour $j$ of the extra letter. Translate $X$ accordingly, and denote the successive weights by $a,b,c$. The offsets in this order are $0,a,-c$. Substituting in~\eqref{edgepolys} gives
\[
 U_{C,j}(Y_0)=-(Y_0+a-b)(Y_0+a-c),\qquad
 V_{C,j}(Y_0)=(Y_0+a-c)(Y_0+b-c).
\]
The two remaining linear factors differ by $-3b\ne0$. Thus $G_{C,j}=Y_0+a-c$. Evaluation at $X=t-a+c$ in the translated coordinate identifies the quotient with $\kk[t]$. For each $j,C$ the lifts~\eqref{edgelift} of $t^r$, $r\ge0$, represent its monomial basis. In particular
\[
 I_{\rm Car}\subsetneq\mathcal K,\qquad
 (\mathcal K/I_{\rm Car})_{4,3}\simeq\kk[t]^{\oplus18}.
\]
Even adjoining finitely many arbitrary relations to $I_{\rm Car}$ cannot generate $\mathcal K$ as a closed ideal. In this discrete quotient their multiples contribute only the span of their projections, by augmentation.

\section{Mixed generators of unbounded degree}\label{growth}

In~\eqref{edgequot} the two ends of a shuffle word carry different factors. We use this distinction to construct generators with arbitrarily many raising letters. The evaluation arguments in this section concern polynomial shuffles. The coordinates need not form an admissible site list.

\subsection{An evaluation on a list of slots}

Fix $C,\dd$ as in~\eqref{edgequot}. Order $n=|\dd|\ge1$ slots with colours $j_l$ of counts $\dd$ and coordinates $t_l=X+\xi_l$ for $\xi_l\in\kk$. Assume that slots of the same colour have distinct coordinates. Say that $l\to h$ is an edge of this list when $N_{j_l j_h}(\xi_l-\xi_h)=0$. Suppose that all edges go forward and that $l\to l+1$ occurs for each $l<n$. If
\begin{equation}\label{twoends}
 U_{C,j_n}(-\xi_n)=0,\qquad V_{C,j_1}(-\xi_1)=0 ,
\end{equation}
then evaluation gives a surjection from~\eqref{edgequot} to $\kk[X]$.

Indeed in the shuffle of single letters, any assignment other than reverse order puts some consecutive pair of the list in forward relative order. Its kernel factor is zero. All factors for the reverse order are nonzero constants. Its first and last letters are assigned to slots $n$ and $1$, respectively. By~\eqref{twoends} the evaluation kills both subspaces of the denominator, after expanding the shorter shuffles in words. The reverse word with every mode zero has nonzero constant value. This proves the claim, including surjectivity over $\kk[X]$.

\subsection{The nine-vertex quiver}

Consider the quiver in Theorem~\ref{growththm}. Here $g=3$ and up to cyclic rotation the only shortest zero-weight walk is the triangle through $a,b,c$. Choose all its offsets zero. Restrict the additional variables to the six colours $A_i,B_i$, $0\le i\le2$. For $k\in\N$ let $A(k)$ be the three slots $A_0,A_1,A_2$ in this order with $\xi=k$ on each, and similarly for $B(k)$. For $p\ge1$ take
\begin{equation}\label{chainlist}
 A(0),\ldots,A(p-1), B(p-1),\ldots,B(0).
\end{equation}
The weight $1$ joins successive $A$ triples and $-1$ joins successive $B$ triples. All other edges are internal to the triples or go from $A_2(k)$ to $B_0(k)$, where the parenthesis denotes the triple. These edges go forward and include the middle step. Among the six colours the only nonconstant $U$ factor is $U_{C,B_2}(X-t)=t-X$, and the only nonconstant $V$ factor is $V_{C,A_0}(X-t)=X-t$. Thus~\eqref{twoends} holds. This proves Theorem~\ref{growththm} by the surjection and reversal.

In fact the entire quotient on these six extra colours can be computed.
\begin{prop}\label{exactnine}
For this quiver and $\dd$ supported on the six colours $A_i,B_i$, the summand~\eqref{edgequot} is free of rank one over $\kk[X]$ if all six counts are equal, and zero otherwise.
\end{prop}
\begin{proof}
Work in $W_{C,\dd}$, so $X=0$. For a fixed word, saying that a coordinate is forced to be $k$ means that every polynomial decoration divisible by $y_h-k$ gives zero, with $h$ the slot in question. Equivalently we may substitute $k$ in any decoration. All subsequent word identities allow arbitrary decorations on the other slots.

The only arrow across the two groups is $A_2\to B_0$. We can therefore move every $B$ to the left of every $A$ using the two-letter relation without division. The leftmost colour must be $B_2$ with coordinate zero and the rightmost $A_0$ with coordinate zero, unless the word is empty. This follows from the two factors above.

Reading the $B$ prefix from the left, the only possible sequence is an initial segment of
\[
 B_2(0),B_1(0),B_0(0),B_2(1),B_1(1),B_0(1),\ldots .
\]
Here and below the displayed number is the forced coordinate. To prove the assertion induct on the length of the prefix, allowing any continuation. If the next colour repeats the last one, the two equal colours interchange with sign $-1$. The previous position is forced before and after interchange. Hence both coordinates are forced to the same value and antisymmetry kills the word. If the next colour is the successor of the last one in the directed triangle, it can be moved one place to the left without division. This gives either a forbidden first colour or the repetition just excluded. The only choice is the predecessor. Multiplying by the linear arrow factor from this new colour to the preceding one permits interchange. The interchanged prefix is already forbidden by the induction hypothesis. Thus the linear factor vanishes on the word in the sense above, forcing the next coordinate. Crossing $B_2\to B_0$ backwards increases the coordinate by one.

Reading the $A$ suffix from the right gives
\[
 A_0(0),A_1(0),A_2(0),A_0(1),A_1(1),A_2(1),\ldots .
\]
Indeed repetitions again give zero, a predecessor moves right without division to a forbidden position, and the successor is forced by the linear factor of the forward arrow. The step $A_2\to A_0$ increases the coordinate by one.

The first $A$ must be $A_2$, since any other colour could pass all the $B$ letters to the forbidden left end. Likewise the last $B$ must be $B_0$. Thus each block has a whole number of triples, say $p$ for $A$ and $q$ for $B$. If $p>q$, the factors required to move the first $A_2$ to the far left have product $\prod_{k=0}^{q-1}(p-1-k)$ on the forced coordinates. This is a unit, so the word vanishes. If $q>p$, moving the last $B_0$ to the far right uses $\prod_{k=0}^{p-1}(k-q+1)$, again a unit. For equal positive counts one word remains with every coordinate forced. Its nonvanishing follows from~\eqref{chainlist}. The empty word also gives rank one. Extending scalars back to $\kk[X]$ proves the proposition.
\end{proof}

\subsection{Three vertices with parallel arrows}

The same unbounded degrees occur on three vertices if we allow parallel arrows. On $0\to1\to2\to0$ give the first two bundles weights $\{0,1,2\}$ and the last weights $\{0,1,14,-20,-8\}$. The only zero-weight triangle uses three zero weights. Choose its offsets to be zero. In~\eqref{chainlist} now use the ordered colours $0,1,2$ for both kinds of triples and offsets
\[
 A(k):\ 16k+(1,2,3),\qquad B(k):\ 16k+(4,6,8),
\]
where $16k$ is added in every coordinate. Equal-colour coordinates are distinct. Within each triple the first two steps have weight $1$ for $A$ and $2$ for $B$. There are no other edges from the first two bundles, as is seen by reducing the offsets modulo $16$. From colour $2$ the possible target residues at colour $0$ are $1,4$. Starting at residue $3$ the five weights give $3,4,1,15,11$, and starting at $8$ they give $8,9,6,4,0$. Hence the edges between triples are exactly
\[
 A_2(k)\to A_0(k+1),\qquad A_2(k)\to B_0(k),\qquad
 B_2(k)\to B_0(k-1)
\]
whenever the targets occur. All go forward. At the final slot the weight $-8$ gives $U_{C,2}(-8)=0$, and at the first slot weight $1$ gives $V_{C,0}(-1)=0$. Neither zero is the cancelled factor of weight zero. The evaluation therefore gives a copy of $\kk[X]$ as a quotient in both bidegrees of Theorem~\ref{growththm} for every $p\ge1$. This is a different weighting from local $\mathbb P^2$.

\section{Unbounded derivative orders and diagonal degrees}\label{deep}

We work throughout this section with~\eqref{twelve}. Put $A=A_0\sqcup A_1\sqcup A_2$ and $B=B_0\sqcup B_1\sqcup B_2$. A closed walk avoiding $x$ can only turn inside $A$ or inside $B$. Each turn then has weight $1$ or $-1$, respectively. Thus every nonempty zero-weight closed walk visits $x$, and by the same argument it visits $y$. The shortest have length eight. In particular every nonempty balanced support contains a point of colour $x$, by following successors until a point repeats.

\subsection{A strictly increasing chain of ideals}

Fix a balanced multiplicity function and list its occurrences as $(i_l,\lambda_l)$, $1\le l\le r$, with repetitions. Give each occurrence its own formal shift $v_l$. For $d\ge1$ let $L_{<d}$ be the linear span in $\widehat C$ of all
\begin{equation}\label{orderjets}
 [z^{-s}]_\infty[v_1^{h_1}\cdots v_r^{h_r}]
 \prod_{l=1}^r\Psi_{i_l}(z+\lambda_l+v_l),
 \qquad s\ge1,\quad h_l\in\N,\quad \sum_l h_l<d ,
\end{equation}
as the nonempty balanced list varies. The coefficients are normalised partial derivatives. At every upper bound the fixed coefficient in~\eqref{orderjets} needs only finitely many modes, by expansion at infinity. Define
\[
 I_{<d}=\overline{\YY(\mathcal K\cap L_{<d})\YY}.
\]
We take the intersection after taking the linear span, since a linear combination can vanish in the tests even when its individual terms do not.

Use the commutative ring $\kk[u_1,\ldots,u_d]/(u_1^2,\ldots,u_d^2)$. For $0\le k\le d$ set $\sigma_k=k+\sum_{j=1}^k u_j$. Define, for $s\ge1$,
\begin{equation}\label{largejet}
 J^{(d)}_s=[z^{-s}]_\infty[u_1\cdots u_d]\,
 \Psi_x(z)\Psi_y(z+\sigma_d)
 \prod_{k=0}^d\prod_{v\in A\cup B}\Psi_v(z+\sigma_k).
\end{equation}
The square-free monomials form a basis, so coefficient extraction is well defined.

\begin{prop}\label{chainjet}
For each $d\ge1$ the elements $J^{(d)}_s$, $s\ge1$, lie in $I_{<d+1}$ and are linearly independent modulo $I_{<d}$. Thus
\[
 I_{\rm bal}=I_{<1}\subsetneq I_{<2}\subsetneq I_{<3}
 \subsetneq\cdots\subseteq I_{\rm Car}\subseteq\mathcal K .
\]
\end{prop}
\begin{proof}
First consider any one site of coordinate $t$ in~\eqref{factors}. Write $h_k=z+\sigma_k-t$. Each occurrence of its colour contributes a denominator $h_k$. For a site of colour $x$ use $k=0$ and for $y$ use $k=d$. The numerator receives a factor from each successor when the site is empty and from each predecessor when occupied. For an arrow of weight $w$ from the site to a successor in position $l$ this factor is $-(h_l-w)$, and for a predecessor in position $l$ it is $h_l+w$.

The two singleton colours always have a cancelling neighbour at the same position. This also holds in the middle layers $A_1,B_1$, for empty $A_0,B_0$ and for occupied $A_2,B_2$. The four other cases are as follows, up to a sign.
\[
\begin{array}{c|c|c}
 \text{site and state}&\text{same-position cancellation}&
                       \text{factor at the other positions}\\ \hline
 A_0\ \text{occupied},\ B_2\ \text{empty}
     & k=0\ \text{at }x &(h_k-u_k)^2\quad (k>0)\\
 A_2\ \text{empty},\ B_0\ \text{occupied}
     & k=d\ \text{at }y &(h_k+u_{k+1})^2\quad (k<d)
\end{array}
\]
In the first row the two neighbours occur at $k-1$, in the second at $k+1$. Each square is divisible by $h_k$ since the corresponding $u_j^2$ is zero. For a fixed site these choices use different numerator occurrences at different positions. Different sites supply their own factors. Thus the product on every state is polynomial in $z$, proving $J^{(d)}_s\in\mathcal K$. With all $u_j=0$ the same choices give successors and predecessors for every occurrence. The underlying list is balanced. Substituting the linear shifts $\sum_{j\le k}u_j$ in the independent Taylor expansions expresses~\eqref{largejet} as a linear combination of total order $d$. This proves membership in $I_{<d+1}$.

For the converse test take $t\in\kk$, a dual number $\epsilon$ with $\epsilon^2=0$, and the vacuum module of Section~\ref{jets} with the following functions,
\begin{equation}\label{deepspecial}
 \begin{aligned}
 B_x(z)&=\frac{\epsilon}{z-t},&
 B_y(z)&=\prod_{m=0}^{d}(z-t-m)^d,\\
 B_a(z)&=(z-t-d-1)^d\quad(a\in A_0),&
 B_i(z)&=1\quad(i\notin\{x,y\}\cup A_0).
 \end{aligned}
\end{equation}
Denote the quotient by $\epsilon\sph_{>0}$ by $V_{d,t}$. As before the other vacuum functions are polynomials, so this is a continuous module and $\epsilon\,1\ne0$.

Every term of~\eqref{orderjets} acts by zero on positive degrees, since it preserves degree and contains a factor of $\epsilon$. On the vacuum, two occurrences of $x$ already give zero. Suppose there is just one, with offset $\lambda$. Follow successors in the support from it. Before leaving $A$ the relative offset increases by one on each return to $A_0$. Thus one meets $y$ at relative offset $0,\ldots,d$ or meets $A_0$ at relative offset $d+1$. The corresponding factor of~\eqref{deepspecial} has a zero of order at least $d$ at $z=t-\lambda$. If $a$ derivatives fall on the $x$ slot and $b$ on that factor, then $d-b\ge a+1$. This cancels the sole possible pole. Hence $I_{<d}$ annihilates $V_{d,t}$ by closedness of its annihilator.

In~\eqref{largejet} only the pole at $z=t$ contributes to the vacuum test. The factor with $m=d$ in $B_y$ yields $(u_1+\cdots+u_d)^d=d!\,u_1\cdots u_d$. The other $y$ factors contribute $(d!)^d$, and the two colours of $A_0$ together contribute $((d+1)!)^{2d}$. Therefore
\begin{equation}\label{detectjet}
 J^{(d)}_s\,1=\epsilon\,(d!)^{d+1}((d+1)!)^{2d}\,t^{s-1}\,1 .
\end{equation}
Varying $t$ proves linear independence. Finally $I_{<1}=I_{\rm bal}$ by Theorem~\ref{first}.
\end{proof}

\subsection{A uniform bound for arbitrary relations}

We next show why allowing all mixed relations of bounded negative degree still leaves a proper ideal. The main point is to choose the vanishing order in~\eqref{deepspecial} independently of the relation.

\begin{lem}\label{vacdetect}
For a nonzero $\kappa\in\mathcal K_{\mathbf p,\mathbf q}$ to act nontrivially on $V_{d,t}$ it is necessary that $\mathbf p=\mathbf q$ and $p_x=q_x=1$. In that case only its pure Cartan block on the vacuum can contribute, with value in $\kk\epsilon\,1$.
\end{lem}
\begin{proof}
By Lemma~\ref{cyclein}, $p_x,q_x\ge1$. Each $f_{x,r}$ and each $p_x[h]$ contributes a factor of $\epsilon$ on the module before taking the quotient, by~\eqref{vacaction}. Thus $q_x\ge2$ gives zero, and if $q_x=1$ the image in the quotient is contained in $\kk\epsilon\,1$. In ordered form a term with raisings cannot have output of degree zero. Without raisings, $p_x\ge1$ forces the unique negative occurrence of $x$ to be Cartan. All lowerings are then of other colours. If any are present, the last lowering to the vacuum extracts $[z^{-1}]_\infty$ of a polynomial by~\eqref{vacaction} and gives zero. Only a pure Cartan term on the vacuum remains. It has equal colour degrees. For each input one can carry out the calculation at a sufficiently high level because its orbit map is continuous.
\end{proof}

\begin{lem}\label{uniform}
For every $N\in\N$ there is an integer $d_0(N)$ such that for all $d\ge d_0(N)$ and $t\in\kk$ the module $V_{d,t}$ is annihilated by every element of $\mathcal K$ supported in $\min(p,q)\le N$.
\end{lem}
\begin{proof}
It suffices by closedness and Lemma~\ref{vacdetect} to consider a single diagonal colour degree with $n\le N$ slots and just one slot, say $j$, of colour $x$. Let $F$ polarise the pure Cartan block of the relation. This block satisfies the vacuum tests~\eqref{probef} with $U^0=\varnothing$, since it alone contributes to the entry from the empty state to itself. We do not need the block to belong separately to $\mathcal K$.

Use Section~\ref{leaf} with $S=\{j\}$, writing $T$ for its parameter $t_j$. In $\kk(T)[\mathbf z]$ form the ideal $\mathfrak b$ generated by $T_{x,T}(\mathbf z)$ of that section and all products obtained from it by the replacements of Lemma~\ref{tree}. It depends on the slot colours and is independent of $F$. We have $\mathfrak b\subseteq\mathfrak a_{\{j\}}$. We claim that
\begin{equation}\label{radical}
 P_N(\mathbf z,T)=\prod_{l:c_l=y}\prod_{m=0}^{N}(z_l-T-m)
 \ \in\sqrt{\mathfrak b}.
\end{equation}
Indeed, work in the fraction field of the quotient by any prime containing $\mathfrak b$. A zero factor of the initial product must occur at an $A_0$ slot with value $T$. At each step replace all the factors that vanish and keep all others. The new product still vanishes. Each vanishing factor thus has a chain of predecessors starting with $x$ at $T$, with the value increasing by the weight of each arrow. If $P_N$ is nonzero, no such chain can reach $y$ within $n$ steps, since the displacement before first reaching $y$ is an integer between zero and $n$. The chain must then stay in $A$. It cannot repeat a slot there, since each turn adds one in characteristic zero. After $n$ steps this is impossible with only $n-1$ slots other than $j$. The intersection of the primes containing $\mathfrak b$ is its radical. This proves~\eqref{radical}, also when no $y$ slot is present.

There are only finitely many lists of at most $N$ colours with one $x$ slot. Hence we can choose $e(N)\ge1$ with $P_N^{e(N)}\in\mathfrak b$ for every such list. Take $d\ge\max(1,N,e(N))$. The polynomial
\[
 H(\mathbf z,T)=\prod_{l\ne j}B_{c_l}(z_l)\big|_{t=T}
\]
from~\eqref{deepspecial} is divisible by this power. Therefore $L_{\{j\}}(H)=0$ over $\kk(T)$. This value is polynomial in $T$ by the finite-coefficient property, so it vanishes at every $t\in\kk$. Multiplication by $\epsilon$ now gives precisely the required vacuum test.
\end{proof}

\subsection{Infinitely many classes in large diagonal degrees}

Fix $N$ and choose $d$ as in Lemma~\ref{uniform}. The annihilator of $V_{d,t}$ is a closed two-sided ideal containing every relation supported in $\min(p,q)\le N$. By~\eqref{detectjet} it misses $J^{(d)}_1$. To find classes modulo all decomposable relations, let $n(d)$ be the least $n$ such that some element of $\mathcal K_{n,n}$ acts nontrivially on $V_{d,t}$ for some $t$. We have
\[
 N<n(d)\le 2+10(d+1).
\]
The upper bound counts the occurrences in~\eqref{largejet}. For $n=n(d)$, write the vacuum value of $\kappa\in\mathcal K_{n,n}$ as $\epsilon f_\kappa(t)\,1$. Here $f_\kappa\in\kk[t]$ since the upper degrees in~\eqref{deepspecial} are uniform in $t$ and each coefficient is polynomial in $t$.

This assignment kills the degree $(n,n)$ part of $\overline{\mathfrak m\mathcal K+\mathcal K\mathfrak m}$. In each product contributing to that degree, the kernel factor either has unequal degrees or is of diagonal degree strictly below $n$. In both cases it annihilates the whole module by Lemma~\ref{vacdetect} and minimality. For each $t$ the test is continuous, so the claim extends to the closure. We obtain a nonzero linear map
\[
 \mathcal Q(\mathcal K)_{n,n}\longrightarrow\kk[t],\qquad
 [\kappa]\longmapsto f_\kappa .
\]

To see that the image is infinite-dimensional, for $l\ge0$ define $\mathsf L_l$ on $\YY$ by
\begin{equation}\label{xshift}
 e_{x,r}\longmapsto e_{x,r+l},\qquad
 p_x[h]\longmapsto p_x[h-l],
\end{equation}
fixing the other generators. This preserves the raising relations by multiplication of the shuffle by the $l$th power of the product of all variables of colour $x$. It sends $\Psi_x(z)$ to $z^l\Psi_x(z)$ and respects~\eqref{mixed}--\eqref{pf} by substitution. It preserves degrees and maps $U_{M+l}$ into $U_M$, so it extends continuously.

It also preserves $\mathcal K$. For a scalar test with $t_a\ne0$ at all $x$ sites, replace $G_x(z)$ by $z^lG_x(z)$ and increase $L$ by $l$. Conjugate the resulting matrices by the diagonal operator with entry $\prod_{a\in S(x)}t_a^l$ on $\ket S$. The raising coefficient at $a\in U(x)$ acquires $t_a^l$, the change in the lowering residue cancels, and the current of colour $x$ is multiplied by $z^l$. Thus on the generators, hence by continuity on $\YY$, the result is the original test composed with~\eqref{xshift}. The vanishing extends to zero site coordinates by the polynomial identity after clearing denominators, using the common bound $M\ge L+b_U$ for the original test on $\mathsf L_l(\kappa)$.

Choose a colour-homogeneous $\kappa\in\mathcal K_{n,n}$ with $f_\kappa\ne0$, possible by finite decomposition at this bidegree. Its pure Cartan block contains $x$ exactly once. In that slot the test for $\mathsf L_l(\kappa)$ uses
\[
 \frac{z^l}{z-t}=\frac{t^l}{z-t}+\frac{z^l-t^l}{z-t}.
\]
The second term is polynomial. Its contribution vanishes by the empty-list vacuum test on the pure block, since all other functions are polynomials. Hence $f_{\mathsf L_l(\kappa)}(t)=t^l f_\kappa(t)$. The image contains the nonzero ideal $f_\kappa\kk[t]$. Since $N$ was arbitrary this proves Theorem~\ref{deepthm}.

The two calculations leave different questions. Formula~\eqref{edgequot} gives the minimal classes along both lowest boundaries, with a finite rank problem for each colour count. In the interior, Theorem~\ref{deepthm} shows that no fixed bound on the smaller degree suffices in general. Determining all interior components, even for the twelve-vertex quiver, remains open.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\pdfbookmark[1]{References}{bibliography}

\end{document}